%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.22in,textheight=9.14in,headheight=14pt,headsep=15pt,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\definecolor{ink}{HTML}{162F44}
\definecolor{tealblue}{HTML}{096862}
\definecolor{redbrown}{HTML}{9B3D22}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=tealblue,citecolor=tealblue,urlcolor=tealblue,bookmarksnumbered=true,pdfauthor={Mingchang Liu},pdftitle={Sudden freezing and the cost of colouring sparse random graphs}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\caps}{\mathcal A}
\newcommand{\calR}{\mathcal R}
\newcommand{\fall}[2]{(#1)_{#2}}

\allowdisplaybreaks[1]
\title[Sudden freezing and the cost of colouring]{Sudden freezing and the cost of colouring\\ sparse random graphs}
\author{Mingchang Liu}
\date{15 December 2026}
\begin{document}
\begin{abstract}
Expose the edges of the complete graph on $n$ vertices in random
order until $q$-colourability first fails, with $q\ge3$ fixed.
At each successful step, put two vertices in the same class if they
agree in every proper $q$-colouring. For each $\varepsilon>0$ there
are constants $T$ and $\alpha>0$ such that, with probability at least
$1-\varepsilon$ for large $n$, at least $\alpha n$ vertices leave
singleton classes at one of the last $T$ successful steps. For fixed
$0<u<v<1$, the $u$- and $v$-quantiles of the failure time differ
by $O(n^{2/3})$. At mean degree $d_q+\delta$, where $d_q$
is the colourability threshold, the limiting minimum number of
monochromatic edges per vertex is at least $c_q\delta^3$ for small
$\delta>0$. Thus $d_q$ is the endpoint of the interval on which the
limiting cost is zero. All three proofs use the edge that first forces
more than $r$ monochromatic edges. In the process with replacement,
its endpoints belong to a single class of size $S$ in the preceding
graph, defined by agreement in every optimal colouring. We bound
the expectation of $(n-1)/(S-1)$ uniformly for $0\le r\le Rn$ and
fixed $R$. The method extends to uniform hypergraphs and random
permutation constraints.
\end{abstract}
\maketitle
\input{intro}
\input{freeze}
\input{model}
\input{terminal}
\input{contract}
\input{budget}
\input{noise}
\input{ending}
\appendix
\input{rates}
\input{variational}
\input{numeric}
\input{limits}
\section*{AI statement}
The author used GPT-6.3 Astra, Claude Opus 5.5 and Gemini 4 Neon
to develop and check proofs, prepare the numerical certificates and
figures, and draft and revise the manuscript. Gemini suggested the
common-neighbour argument. Claude pointed out the connection between
the terminal moment and the time spent with forced pairs. The author
takes full responsibility for all mathematical results and the contents
of this manuscript.
\clearpage
\input{references}

\end{document}

%% file: intro.tex
\section{Introduction}

Consider the complete bipartite graph $K_{2,r}$ with $r\ge2$.
Give the vertices $a,b$ in the part of size two the same colour.
Each of their $r$ neighbours can choose either of the other two
colours independently. Add the edge $ab$. The
graph is still three-colourable, but in every proper three-colouring
all $r$ neighbours must take the third colour. One edge has forced
$\binom r2$ pairs to agree.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    vertex/.style={circle,draw=ink,fill=white,minimum size=5.6mm,
                   inner sep=0pt,font=\small,text=ink},
    forced/.style={vertex,draw=tealblue,fill=tealblue!23,thick},
    old/.style={draw=ink!68,line width=.52pt},
    new/.style={draw=redbrown,line width=1.35pt}]
    \foreach \side/\offset in {0/0,1/6.2}{
      \begin{scope}[xshift=\offset cm]
        \coordinate (a) at (0,1.08);
        \coordinate (b) at (0,-1.08);
        \foreach \i/\x in {1/-1.56,2/-.52,3/.52,4/1.56}{
          \coordinate (v\i) at (\x,0);
          \draw[old] (a)--(v\i)--(b);
        }
        \ifnum\side=1
          \draw[new] (a)--(b);
          \draw[tealblue,densely dashed,rounded corners=3mm,line width=.65pt]
             (-1.94,-.42) rectangle (1.94,.42);
          \node[right,font=\footnotesize,text=tealblue] at (1.94,0) {one class};
          \foreach \i in {1,...,4}
            \node[forced] at (v\i) {\(x_{\i}\)};
        \else
          \foreach \i in {1,...,4}
            \node[vertex] at (v\i) {\(x_{\i}\)};
        \fi
        \node[vertex] at (a) {\(a\)};
        \node[vertex] at (b) {\(b\)};
      \end{scope}
    }
    \draw[-{Stealth[length=2.1mm]},line width=.85pt,redbrown]
      (2.22,0)--node[above,font=\small]{add \(ab\)}(3.98,0);
  \end{tikzpicture}
  \caption{In three colours all six equality classes are initially
  singletons. The new edge \(ab\) makes \(x_1,\ldots,x_4\) a single
  class in every proper colouring. The dashed outline marks that class.}
  \label{fig:fan}
\end{figure}

How often does a single edge have such an effect in a random graph?
Call two vertices \emph{frozen together} if they agree in every
proper $q$-colouring. This is an equivalence relation. A vertex is
\emph{active} if it belongs to a class of size at least two.
Culberson and Gent~\cite{CG} observed a sudden drop in the number
of classes in experiments on three-colouring. We prove that a drop
of linear size occurs close to the first failure of colourability.

\newpage
\begin{theorem}[Sudden freezing]\label{thm:jump}
Let $q\ge3$ be fixed. Expose the edges of the complete graph on $n$
vertices in uniform random order. Given $\varepsilon>0$, there are
$\alpha>0$ and an integer $T$, depending only on $q,\varepsilon$, such
that, for every sufficiently large $n$, the following events hold
jointly with probability at least $1-\varepsilon$. In each case the
insertion occurs among the last $T$ that leave the graph colourable.
\begin{enumerate}
\item One insertion makes at least $\alpha n$ vertices active for the first
time and decreases the number of classes by at least $\alpha n$.
\item One insertion increases the size of a largest class by at least
$\alpha n$ and creates at least $\alpha^2n^2/2$ newly frozen pairs.
\end{enumerate}
The two conclusions may use different insertions.
\end{theorem}

The fraction $\alpha$ may depend on the required confidence. The last $T$ successful insertions form a short interval
whose location is random. Wilson~\cite[Corollary~6]{Wilson} proved
that the transition in edge count has width at least of order
$\sqrt n$. We bound this width from above and relate it to the
number of edges one must delete to restore colourability.

For a graph $G$, let $V(G)$ be the minimum number of monochromatic edges
in a $q$-colouring, allowing arbitrary maps to $[q]=\{1,\ldots,q\}$.
Equivalently, $V(G)$ is the fewest edges one must delete to obtain a
properly colourable graph. Write $G(n,m)$ for the uniform simple graph
with $m$ edges and put
\[
 a(d)=\lim_{n\to\infty}\frac1n \E V(G(n,\lfloor dn/2\rfloor)),
 \qquad D=d_q=\sup\{d:a(d)=0\}.
\]
Here and throughout, $d$ is mean degree, up to rounding. The limit is
known by interpolation~\cite{BGT}. We recall the proof in a more general
form below. Let $G_m$ instead consist of $m$ independent uniform unordered
pairs of distinct vertices, counting multiplicity, and set
$H_r=\min\{m:V(G_m)>r\}$ for integer budgets $r\ge0$.

\begin{theorem}[Cost and width]\label{thm:main}
For every fixed $q\ge3$, the colourability threshold of
$G(n,\lfloor dn/2\rfloor)$ and $G(n,d/n)$ coincides with $D$. At fixed $d<D$ the graph is
colourable with probability tending to one. At fixed $d>D$ the
probability of colourability is at most $\exp(-c_dn)$ for large $n$.
For every $B>D$ there is $c=c(q,B)>0$ such that
\begin{equation}\label{eq:cubic}
 c\delta^3\le a(D+\delta)\le\delta/2
 \qquad(0<\delta\le B-D).
\end{equation}
For each fixed $R<\infty$, in the independent pair process,
\[
 \sup_{0\le r\le Rn}\E|H_r-\E H_r|^{3/2}\le C_{q,R}n,
 \qquad
 \frac{2\E H_0}n\le D+C_q n^{-1/3}
\]
for $n\ge4q$. The constants $c(q,B),C_{q,R}$ and $C_q$ are
effective for rational $B,R$. For rational $d>D$ the exponent
$c_d$ is effective using Appendix~\ref{sec:variational}.
\end{theorem}

For fixed $0<u<v<1$, the $u$- and $v$-quantiles of the first
failure time differ by $O(n^{2/3})$ edges, with or without
replacement. The estimate for the mean is one-sided.

\subsection{The edge that exceeds the budget}

Here is the estimate behind both theorems. In $G_{H_r-1}$ group
vertices by agreement in \emph{every} colouring of minimum cost.
The next pair raises the minimum, so its endpoints belong to the
same class. If $S_r$ is the size of that class, then
\begin{equation}\label{eq:opening}
 \sup_{n\ge4q}\ \max_{0\le r\le Rn}
 \E\frac{n-1}{S_r-1}<\infty
 \qquad(0\le R<\infty).
\end{equation}
This is the graph case of Theorem~\ref{thm:terminal}.

To see why the reciprocal occurs, expose the first endpoint of a
fresh pair. If its class has size $s$, the probability that the
pair raises the cost is $(s-1)/(n-1)$. Weighting such a crossing
by the reciprocal cancels that probability whenever $s>1$.
At cost zero the left side therefore controls the sum of the
expected active fractions up to failure. But the last colourable
graph already has a large class. These two facts force a jump
(Section~\ref{sec:freeze}).

For the width estimate, discard the crossing pair and start afresh
from the same graph. Every pair inside the class of size $S_r$ still
raises the cost. The mean wait for a pair with both endpoints
in this class is $\binom n2/\binom{S_r}2$. A new crossing occurs
no later, so \eqref{eq:opening} bounds the expected square root of
the waiting time. A summation
over prefixes then bounds the $3/2$ moment of the delay caused by
deleting one edge. This gives the window by martingale differences.
Summing the same estimate over the monochromatic edges of an optimal
colouring gives the cubic bound (Section~\ref{sec:budget}).

\subsection{Earlier work}

Achlioptas and Friedgut~\cite{AF} proved sharpness about a sequence
of locations. Aronow and Lopatto~\cite[Theorems~1.1 and 1.2]{AL} and
Carenini~\cite[Theorems~1.2 and 1.3]{Carenini} established convergence
of the locations. For the process with replacement, the former give
a fixed-confidence window of order at most $n/(\log n)^{3/2}$.
Carenini proves that the probability of a deviation from the
mean exceeding $n/(\log n)^2$ tends to zero. The estimates in \cite[(3.6) and (5.6)]{Carenini}
also allow any fixed power of $\log n$ in the denominator.
Convergence alone leaves room for an interval of degrees on which
a typical graph needs deletions but their number is sublinear. Theorem~\ref{thm:main}
rules out that interval. This gives the graph-colouring case of the
exponential-decay conjecture of Bayati, Gamarnik and Tetali
\cite[Conjecture~1]{BGT} in the loopless model. Kang and McDiarmid
\cite[Proposition~15]{KM} explain the equivalence with the zero set of
the limiting cost. Their question about a linear lower bound in
\eqref{eq:cubic} remains open.

The frozen pairs and active vertices of a colourable graph are the
constraint and variable backbones of Istrate, Boettcher and
Percus~\cite[Definitions~3 and 4]{IBP}. Boettcher and Percus~\cite{BP}
also studied agreement in minimum-cost three-colourings numerically.
We compare all minimisers. A vertex frozen within a
cluster~\cite{CO} can take a different colour in another cluster.
Molloy~\cite{Molloy} studies whether one can change a vertex's
colour by a sequence of small recolourings starting from a given
proper colouring. A frozen pair here agrees even across colourings
that no such sequence connects.

Our proof of \eqref{eq:opening} builds on the deletion and
identification arguments of Aronow and
Lopatto~\cite[Lemmas~4.3, 5.3 and 6.9]{AL} and
Carenini~\cite[Sections~4 and 5]{Carenini}. We track powers of the
class size, choosing the power only after fixing how many vertices
to identify. The resulting bound grows at most exponentially in
that number. It is summable against the Poisson degree probabilities
at a deterministic time (Sections~\ref{sec:terminal}
and~\ref{sec:contract}).

While the minimum cost stays fixed, minimisers can only disappear.
When it rises by one, every old minimiser remains optimal and new
ones can enter. This is why the deletion argument has to keep track
of two consecutive cost levels. Related deletion estimates for
satisfiability appear in OpenAI~\cite[Lemma~4.1 and Proposition~4.6]{OAI}
and Panchenko~\cite[Proposition~5.2 and Lemma~5.3]{SAT}. In ordinary
colouring, symmetry precludes forcing the colour of a single vertex.
It still permits a forced agreement between two vertices.

\subsection{Other constraints and consequences}

In Section~\ref{sec:model} each edge has size $k$ and each incidence
carries an independent uniform permutation from a fixed subgroup of
$S_q$. An edge incurs a cost if its permuted colours all agree.
For $k,q\ge2$, except $(k,q)=(2,2)$, we obtain a fixed-confidence
window of $O(n^{k/(2k-1)})$ edges. For ordinary hypergraph
two-colouring and signed not-all-equal satisfiability, Carenini
\cite[Theorems~8.8 and 9.8]{CareniniSAT} gave logarithmic improvements
on a linear window. Zakharov~\cite[Theorems~1.1 and 1.2, Lemma~3.5]{Zak}
proved threshold existence and comparison, and bounded the variance
of the capped first failure time by $O(n^{1+1/k+1/(k-1)})$.
Our bound on fixed quantiles improves the one obtained from that
variance estimate and extends to positive budgets.

For $k=2$ and the full group $S_q$, threshold existence answers
Conjecture~1 of Dani, Moore and Olson~\cite{DMO}. Their Conjecture~2
asks whether this threshold equals the ordinary one.
Section~\ref{sec:noise} proves that for three colours the fully
random threshold persists if arbitrary prescribed labels are
retained independently with probability at most $2/5$ and all
other labels are redrawn uniformly.

Appendix~\ref{sec:rates} studies the next edge and the $2$-core of
a graph conditioned to be colourable above the threshold.
Appendix~\ref{sec:variational} gives a variational test for linear
growth of the cost and proves computability of $d_q$.
Appendix~\ref{sec:numeric} certifies $d_3<4.6865077$ using the
bound of Ayre, Coja-Oghlan and Greenhill~\cite{ACG}.
Appendix~\ref{sec:limits} gives counterexamples to stronger moment
estimates.

%% file: freeze.tex
\section{A sudden increase in forced agreement}\label{sec:freeze}

The graph in Figure~\ref{fig:fan} illustrates the effect of one edge.
In the random process we can force a large change without finding
a particular subgraph. It suffices to know how much time the process
spends with many active vertices and how large a class it has at
the last colourable step.

\subsection{Time spent with forced partners}

Let \(q\ge3\) be fixed and \(n>q\). In a uniform random order of the
edges of the complete graph, let \(K\) be the last colourable index.
Up to \(K\), two vertices are equivalent if their colours agree in
every proper colouring. Call a vertex \emph{active} if its class has
at least two members. Write \(f_m\) for the fraction of active vertices,
\(c_m\) for the number of classes and \(s_m\) for the largest class size.
As long as the graph remains colourable, classes can only merge. Thus
\[
  L_m=\frac{s_m-1}{n}\ \le\ J_m=1-\frac{c_m}{n}\ \le\ f_m
\]
are nondecreasing, since \(n-c_m\) is the sum of \(|C|-1\) over classes
\(C\). Set all three quantities to zero at negative indices.

We also draw independent uniform loopless pairs with replacement.
Let \(H_0\) be the first failure in this process, and denote the active
fraction after \(m<H_0\) draws by \(\widehat f_m\). Immediately before
failure the endpoints of the failing pair lie in a common class of
size \(S\). Put \(Z=(n-1)/(S-1)\). The input from
Theorem~\ref{thm:terminal} is \(\E Z\le C_q\) for ordinary edges at
budget zero. For $q<n<4q$ use $Z\le n-1$ and enlarge $C_q$.

Expose a uniform first endpoint of the next pair. If its class has
size \(s>1\), the conditional probability of failure is
\((s-1)/(n-1)\). On failure the weight \(Z\) cancels this probability
exactly. A singleton contributes zero. Summing over all prefixes gives
\[
  \E\widehat A=\E Z,\qquad
  \widehat A=\sum_{m=0}^{H_0-1}\widehat f_m .
\]
The order of first appearances is a uniform simple edge order.
Repeats preserve all proper colourings, so both processes reach the
same last colourable graph after multiplicities are forgotten. Every
simple prefix up to that point is visited at least once. Since
\(s_K\ge S\), we obtain
\begin{equation}\label{eq:freeze-area}
  A=\sum_{m=0}^{K}f_m,\qquad
  \E A\le C_q,\qquad
  \E L_K^{-1}\le \frac{n}{n-1}\E Z\le 2C_q .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:jump}]
For \(X\in\{f,L\}\), write
\(B_X=\max_{1\le m\le K}(X_m-X_{m-1})\).
Each \(B_X\) is positive, since \(X_K\ge L_K>0\).
Reading backwards, \(X_{K-j}\ge (X_K-jB_X)_+\).
The sum of these lower bounds dominates the area of a triangle, giving
\[
 A\ge \int_0^\infty (X_K-uB_X)_+\,du
   =\frac{X_K^2}{2B_X}.
\]
By H\"older's inequality and~\eqref{eq:freeze-area},
\[
 \E B_X^{-1/3}
 \le (2\E A)^{1/3}(\E L_K^{-1})^{2/3}\le C'_q,\qquad
 \Pp(B_X\le\alpha)\le C'_q\alpha^{1/3}.
\]
Also \((T+1)f_{K-T}\le A\) for every integer \(T\ge1\).
On \(f_{K-T}<\alpha\), every increase of size at least \(\alpha\)
occurs among the last \(T\) successful insertions. The probability
that one of the two quantities lacks such an increase there is at most
\[
 2C'_q\alpha^{1/3}+\frac{C_q}{\alpha(T+1)} .
\]
Choose \(\alpha\) small and then \(T\) large. On $B_f>\alpha$,
at least $\alpha n$ vertices are active by step $K$. None is
isolated, so $2K\ge\alpha n$ and $K\ge T$ for large $n$.

Every merger of
\(h\ge2\) classes activates at most \(h\) singletons and removes
\(h-1\ge h/2\) classes. Summing over simultaneous mergers gives
\(J_m-J_{m-1}\ge(f_m-f_{m-1})/2\). Thus halving the chosen
constant gives the first assertion at a single insertion.

For the second assertion, suppose $s_m\ge s_{m-1}+\alpha n$.
The old classes making up a largest new class have sizes
$a_i\le s_{m-1}$ summing to $s_m$. At least
\[
 \tfrac12\bigl(s_m^2-\textstyle\sum_i a_i^2\bigr)
 \ge \tfrac12 s_m(s_m-s_{m-1})\ge \tfrac12\alpha^2 n^2
\]
unordered pairs have just become forced to agree.
\end{proof}

\subsection{Deleting edges or restarting the process}

Forget the order of the last colourable graph. Conditional on this graph,
all orders of its \(K\) edges are equally likely. Every prefix is
colourable and the chance that the next edge is fatal depends only
on the edge set. Deleting \(t\) uniformly chosen edges, or all edges
if \(t>K\), therefore leaves an expected active fraction of
\(\E f_{K-t}\le C_q/(t+1)\), averaging over the graph as well.

Instead, discard the observed failing edge and sample \(t\ge1\) fresh
edges without replacement from the full complement, including that
edge among the possibilities. Every pair inside a largest class is
missing and remains fatal until failure. The conditional probability
of surviving all \(t\) additions is at most
\[
 \exp\left(-t\binom{s_K}{2}\big/\binom n2\right)
 \le e^{-tL_K^2}.
\]
Count exhaustion as failure. Since \(x e^{-tx^2}\le(2et)^{-1/2}\)
for \(x>0\), \eqref{eq:freeze-area} bounds the unconditional probability
by \(O_q(t^{-1/2})\). Thus a diverging number of random deletions leaves
a vanishing active fraction in probability, whereas the same number
of fresh additions destroys colourability with probability tending to one.

\subsection{A second moment and the transition width}

These experiments are centred at the random index \(K\). Wilson's
lower bound~\cite{Wilson} on the width of the transition is of order
\(\sqrt n\). A sufficient condition for a matching upper bound at
fixed confidence is
\begin{equation}\label{eq:freeze-second}
 \sup_{n>q}\E\widehat A^2<\infty .
\end{equation}
To see this, return to independent pairs. Let \(p_m\) be the conditional
failure probability at a colourable prefix, and let \(R\) count draws
to failure from the last colourable prefix using a fresh independent
continuation. Weighting the expected remaining time at each prefix by
the probability of failing on the next draw gives
\[
 \E R=\E\sum_{m<H_0}p_m(H_0-m)
 \le \E\sum_{m<H_0}\widehat f_m
                  \sum_{\ell=m}^{H_0-1}\widehat f_\ell
 \le \E\widehat A^2 .
\]
Indeed failure requires two distinct active vertices, so
\(p_m\le\widehat f_m^2\), and activity persists up to failure.

For completeness, an independent test pair is fatal on a final interval
of colourable prefixes of length \(W_0\), possibly zero. Summing the
first \(W_0\) odd integers backwards along that interval gives
\[
 \E W_0^2=\E\sum_{m<H_0}p_m\bigl(2(H_0-m)-1\bigr)=2\E R-1 .
\]
Here $\E\sum_{m<H_0}p_m=1$ since $H_0<\infty$ almost surely.
Cap \(H_0\) at \(M=\lfloor bn\rfloor\). Deleting a prescribed occurrence,
keeping the original indices, delays the capped time by at most the
length of that interval in the stream with the occurrence omitted,
using the omitted pair as the independent test. Indeed every index
of the delay is colourable without that pair and fails with it.
Two resamplings share the same deleted stream. The Efron--Stein
inequality therefore bounds the variance of the capped time by
\(2M\E W_0^2\). For sufficiently large fixed \(b=b(q)\), the discarded
tail has exponentially small second moment, by a union bound over
\(q^n\) assignments, each hit with probability at least \(1/(2q)\)
per draw for \(n\ge2q\). Up to the cap the repeat count has bounded
second moment, since each draw repeats with conditional probability
at most \(M/\binom n2\). Removing repeats thus gives \(\Var K=O_q(n)\)
under~\eqref{eq:freeze-second}. The first moment in
\eqref{eq:freeze-area} leaves this condition open.

%% file: model.tex
\section{The model and the limiting cost}\label{sec:model}

Fix integers $q,k\ge2$ with $(q,k)\ne(2,2)$, and a subgroup $K\le S_q$.
From here on $K$ denotes the group. An occurrence consists of a uniform
$k$-subset $e$ of $[n]$ and an independent uniform $g_v\in K$ for each
$v\in e$. Its cost at $\sigma\in[q]^n$ is one if all $g_v\sigma(v)$,
$v\in e$, agree, and zero otherwise. All occurrences are independent.
The trivial group gives ordinary colouring. For $k=2$, the forbidden
equality is $\sigma(u)=g_u^{-1}g_v\sigma(v)$, with a uniform relative
permutation. For $q=2$ and $K=S_2$ we have not-all-equal clauses with
independent fair signs.

Use $V$ for minimum total cost, $G_m$ for the first $m$ occurrences,
and $H_r=\min\{m:V(G_m)>r\}$ as before. We call an occurrence
\emph{fatal} at a given instance if adding it increases $V$. Since
costs are integral, the increase is then one. Denote the limiting
mean cost per vertex at $m=\lfloor dn/k\rfloor$ by $a_K(d)$ and its
zero endpoint by $D_K$, suppressing $k,q$.

\begin{theorem}\label{thm:groups}
For the independent occurrence process the limits $a_K(d)$ exist,
and $0<D_K<\infty$. For fixed $d<D_K$,
$V=0$ with probability tending to one. For fixed $d>D_K$ the probability
that $V=0$ is exponentially small in $n$. Put
\[
 p=2-1/k,\qquad \alpha=1-1/p=(k-1)/(2k-1).
\]
For fixed $B>D_K$ and $R<\infty$, there are $c,C>0$ such that
\[
 c\delta^{1/\alpha}\le a_K(D_K+\delta)\le \delta/k
 \quad(0<\delta\le B-D_K),\qquad
 \E|H_r-\E H_r|^p\le Cn\quad(0\le r\le Rn)
\]
for all sufficiently large $n$. If $K\le K'\le S_q$, then
$a_K(d)\ge a_{K'}(d)$ and $D_K\le D_{K'}$.
The fixed-density conclusions and the $O(n^{1/p})$ fixed-confidence
window in edge count also hold when the underlying edges are chosen
without replacement. In this finite process set the first crossing
index to $\binom nk+1$ if the budget is never exceeded. For graphs, the fixed-density assertions also
hold for $G(n,d/n)$ with the same independent marks.
\end{theorem}

For instance, edges of size three give a window of order at most
$n^{3/5}$ and a lower bound $c\delta^{5/2}$ for the limiting cost.
Both exponents come from the same comparison. A class occupying a
fraction $x$ of the vertices can make a fresh incident edge fatal with
probability of order $x^{k-1}$, whereas an unrestricted edge must
hit the class at all $k$ positions. Section~\ref{sec:budget} converts
this difference of one power into the moment $p$.

\subsection{The add-one calculation}

Temporarily take a Poisson number of occurrences of mean $dn/k$,
choosing their $k$ positions independently with replacement, each
with its own mark. For a fixed instance let $\Omega$ be its nonempty
set of minimisers. Read the colour of vertex $v$ across all of them,
forming the word $w_v=(\sigma(v))_{\sigma\in\Omega}$.
Let $\nu$ be the empirical law of these words and let $P_K$ denote
averaging over the action of $K$ on their letters. An occurrence is
fatal precisely when all its transformed words agree. Hence its
conditional probability of being fatal is
\begin{equation}\label{eq:word}
 \Phi_K(\nu)=\sum_w (P_K\nu)_w^k .
\end{equation}
The expression is convex in $\nu$. In particular for ordinary graphs
it is the sum of the squares of the class proportions. The use of
\emph{all} minimisers is essential even at positive cost.

Partition the vertices into blocks of relative sizes $x_i$ and
word laws $\nu_i$. At parameter $t\in[0,1]$ superpose independent
global and within-block Poisson processes with respective means
$(1-t)dn/k$ and $t x_i dn/k$. Differentiating Poisson probabilities
amounts to adding one occurrence. Thus the derivative of $\E F(V)$
for a nondecreasing function $F$ with bounded differences is
\[
 \frac{dn}k\E\left[(F(V+1)-F(V))
 \left(\sum_i x_i\Phi_K(\nu_i)-\Phi_K\Big(\sum_i x_i\nu_i\Big)\right)
 \right]\ge0 .
\]
The end instance is a disjoint union. With $F(v)=v$, subadditivity
and Fekete's lemma give existence of the limit. This is the
interpolation of \cite[Proposition~2]{BGT}. With $F(v)=\ind_{\{v>0\}}$
we also obtain supermultiplicativity of the probability of success.
Replacing marks from $K$ by marks from $K'$ decreases the mean cost
by the same calculation, since $P_{K'}P_K=P_{K'}$ and averaging
decreases the sum of $k$th powers.

Restoring distinct vertices within each occurrence changes $O(1)$
occurrences in expectation. Replacing the Poisson count by its rounded
mean costs $O(\sqrt n)$ more. A replacement changes $V$ by at most one,
so the limiting cost is unchanged and bounded differences give
exponential concentration at each fixed positive deviation in $V/n$.
Coupling by adding occurrences makes $a_K$ nondecreasing and
$1/k$-Lipschitz. For $m=O(n)$ the probability that all underlying
$k$-sets are distinct is bounded away from zero, by the product
$\prod_{i<m}(1-i/\binom nk)$. Conditioning on this event transfers
concentration and hence the mean limit to simple hypergraphs.
This argument for the cost does not transfer exact success from the
model with repeated positions. A loop alone destroys ordinary
graph colourability.

\subsection{The ends of the density range}

For $n\ge 2kq$ every fixed assignment violates a fresh occurrence
with probability at least $\pi=(2q|K|)^{-k}$. Require identity marks
and all endpoints in a largest colour class of the assignment.
A binomial lower tail and a union bound over $q^n$ assignments give
$D_K<\infty$ and exponential decay of success for large $d$.
For every fixed $d>D_K$ exponential decay follows already from
concentration and positivity of $a_K(d)$.

For $k\ge3$ it suffices at low density to rule out a nonempty
subhypergraph of minimum degree two or greater. On $v$ vertices
this requires $h=\lceil 2v/k\rceil$ internal occurrences. For small
enough $d$ a union bound gives
\[
 \sum_{v=k}^n\binom nv\binom mh(v/n)^{kh}
 \le\sum_{v=k}^n
 \left[e(ed/2)^{2/k}(v/n)^{1-2/k}\right]^v=o(1)
\]
by dominated convergence. Remove vertices of degree at most one
and colour in reverse order. A last vertex of an edge has at most
one forbidden colour. For $k=2$ work on the simple graph. For $ed<1$
the expected number of sets spanning a tree and at least two extra
edges is bounded by
\[
 \sum_{v=2}^n\binom nv v^{v-2} v^4(d/(n-1))^{v+1}
 \le C_d n^{-1}\sum_{v\ge2}v^2(ed)^v=o(1).
\]
Each component then has at most one cycle and can be greedily
coloured with $q\ge3$. This proves $D_K>0$. It remains to pass from
vanishing cost density to exact success at every smaller degree.

%% file: terminal.tex
\section{A terminal class and the degree of its root}\label{sec:terminal}

We return to independent occurrences on $k$ distinct vertices. Give
their arrivals rate one in continuous time and denote the resulting
instance by $G_n(t)$. Write $b=|K|$ and $\ell=k-1$.
A \emph{stage} is the interval during which the
minimum cost is exactly $r$. It ends at the first time $\tau_r$ at
which the minimum exceeds $r$. Select a uniform endpoint of the
occurrence ending the stage. We shall use its class in the graph
immediately before the crossing, without the crossing occurrence itself.

A vertex $v$ gives $b$ copies $(v,g)$, one for each $g\in K$.
Call $v$ the \emph{base} of the copy and $gw_v$ its word, using the
minimisers of the current instance. There are $L=bn$ copies. For a
root $u$ put
\[
 \mathcal C=\{(v,g):gw_v=w_u\},\qquad s=|\mathcal C|.
\]
On an incident test edge we may assume the root label is the identity.
Multiply all labels on the left by the inverse of the root label.
The remaining $\ell$ labels are still independent uniforms.

Let \(p_u\) be the probability that an independent incident edge is fatal, that
is, raises the current minimum. At the selected root we have $p_u>0$, since the
actual crossing
is a possible incident edge. Put $Z=1/p_u$ there. If no crossing
occurs, take $\tau_r=\infty$ and give capped variables value zero. Write $\Delta$
for the occurrence degree of the selected root immediately before the crossing.
For $\Lambda>0$ set $\caps=\{\tau_r\le\Lambda n\}$ and let constants denoted by
$C$ depend on $k,q,K,\Lambda$ unless
subscripts specify otherwise. The elementary hazard identity for any nonnegative test function $F$ is
\begin{equation}\label{eq:hazard}
 \E[F;\caps]=\int_0^{\Lambda n}
 \E[\ind_{\{V=r\}}p_u F(G,u)]\,dt,
\end{equation}
using an independent uniform root on the right and zero integrand at \(p_u=0\).

Indeed, at time $t$ the rate of arrival is one, and selecting a
uniform endpoint first gives a uniform vertex followed by a uniform
incident occurrence. A crossing at that instant requires $V=r$ and
a fatal occurrence. Integration counts a single crossing.

\begin{theorem}[Terminal moment]\label{thm:terminal}
For each fixed $\Lambda>0$,
\[
 \sup_{n\ge k,\ r\ge0}\E[Z\ind_{\caps}]\le C(k,q,b,\Lambda).
\]
For each fixed $R<\infty$ we have $\E Z\le C(k,q,b,R)$ without the cap
when $n\ge2kq$ and $0\le r\le Rn$.
\end{theorem}

For ordinary graphs $p_u=(s-1)/(n-1)$, which recovers the variable in
Section~\ref{sec:freeze}. We first bound the degree generating function weighted by
$p_u^a$. This weight discounts large degrees when the class is small.
Section~\ref{sec:contract} removes the weight by induction on
the number of vertices. We use the estimates in the following order.
\[
 \begin{array}{ccccc}
 \text{counting lemma} &\Longrightarrow& \text{class growth}
    &\Longrightarrow& \text{weighted degree bound}\\
 &&&&\Downarrow\\[-2pt]
 \text{terminal moment} &\Longleftarrow& \text{root deletion}
    &\Longleftarrow& \text{identification at smaller sizes}.
 \end{array}
\]
The downward step uses the terminal moment only on fewer vertices.
The final step sums the identification bounds over the degree of a
uniform vertex at a fixed time.

\subsection{A counting lemma}

Consider first an ordinary graph. Fix $u$ and take $x,y$ outside
its class. Adding $ux$ leaves the cost unchanged. It brings $y$ into
the class of $u$ precisely when every old minimiser satisfies
\[
 \sigma(x)=\sigma(u)\quad\text{or}\quad \sigma(y)=\sigma(u).
\]
Indeed the insertion discards exactly the minimisers satisfying
the first equality. This gives a symmetric relation on the vertices
outside the class. For a hyperedge we shall count common neighbours
in the analogous relation on copies. The estimate below compares
sets of size $m$ with their one-point extensions.

\begin{lemma}\label{lem:common}
For a symmetric irreflexive relation \(\calR\) on a finite set \(W\), write
\(R(A)=\bigcap_{x\in A}\calR(x)\), \(d_A=|R(A)|\) and \(d_y=|\calR(y)|\). For
each \(m\ge1\), \(s\ge1\), \(0<\gamma\le1\), there is a constant depending only
on \(m\) such that
\begin{equation}\label{eq:common}
 \sum_{|A|=m}d_A(s+d_A)^\gamma
 \le C_m\left[
 s\sum_{|A|=m}d_A(s+d_A)^{\gamma-1}
 +\sum_{|B|=m+1}d_B(s+d_B)^{\gamma-1}\right].
\end{equation}

\end{lemma}

\begin{proof} Put \(w(d)=(s+d)^{\gamma-1}\). Only \(\sum d_A^2 w(d_A)\) needs
control. Terms with \(d_A\le4m\) are immediate. For any \(A\), count extensions
by a neighbour of a vertex in \(R(A)\). Since \(w\) is decreasing and
\(d_{A\cup\{z\}}\le d_A\),
\[
 \sum_{|A|=m}\sum_{y\in R(A)}(d_y-m)w(d_A)
 \le(m+1)\sum_{|B|=m+1} d_B w(d_B).
\]
This controls the terms with \(d_A>4m\) in which at least half of \(R(A)\) has
\(d_y\ge d_A\). Otherwise choose \(B\) of size \(m+1\) from the more than
\(d_A/2\) neighbours of smaller degree. There are at least $(d_A/(2m+2))^{m+1}$
choices by
$\binom{h}{m+1}\ge(h/(m+1))^{m+1}$ for $h\ge m+1$. Symmetry gives \(A\subseteq
R(B)\) and \(m\le d_B<d_A\). The total of \(d_B^{1-m} w(d_B)\) over these \(B\)
is at least \(c_m d_A^2 w(d_A)\). Each \(B\) can be charged by at most
\(\binom{d_B}m\) sets \(A\). Summing the small-degree terms, the extensions and
the last
charges proves \eqref{eq:common}. Including the term with factor $s$,
one may take
\[
 C_m=1+4m+8(m+1)/3+(2m+2)^{m+1}/m!\le(8m)^{2m+2}.
\]
\end{proof}

\subsection{A weighted generating function}
We may assume $n\ge2k^2$. At smaller sizes the degree on
$\caps$ is bounded by the number of arrivals before $\Lambda n$,
a Poisson variable of mean $\Lambda n$. With \(\ell=k-1\), \(p_u\le C_k(s/L)^\ell\), by
initially sampling copies with replacement and conditioning on
distinct bases excluding $u$. For $n\ge2k^2$ the excluded probability is
at most $(\binom{\ell}{2}+\ell)/n\le1/2$, so one may take $C_k=2$
in this bound. We will prove
\begin{equation}\label{eq:gf}
 \E[Z^{-a} z^\Delta;\caps]
 \le C(1+(z-1)/a)\exp(C(z-1)),\quad
 0<a\le1/\ell,\ z\ge1.
\end{equation}

\subsubsection*{Class growth}

Set \(\gamma=\ell a\) and \(\Phi=s^\gamma/\gamma\) at level \(V=r\), \(1/\gamma\)
below, \(L^\gamma/\gamma\) above. This potential is nondecreasing. On the
complement $W$ of $\mathcal C$ relate \(x,y\) when in each minimiser at least one
of their transformed colours equals the root colour. This relation is symmetric
and irreflexive. If a proposed test edge has nonempty intersection \(B\) with
\(W\), survival forces all of \(R(B)\) into $\mathcal C$. Indeed if some such
copy differs from \(u\), every endpoint of the new edge agrees with \(u\). At
exit the assigned potential dominates the same proposed growth.
This argument uses a general incoming edge, which need not meet $u$.

In particular a proposed gain of $d_B$ gives potential increase at
least $d_B(s+d_B)^{\gamma-1}$, by integration of $x^{\gamma-1}$.
On the exact stage define
\[
 T=L^{-k}\sum_{m=1}^{\ell}\binom{s-1}{\ell-m}
 \sum_{|A|=m}d_A(s+d_A)^\gamma ,
\]
and put it zero elsewhere. Apply \eqref{eq:common} and use
\(s\binom{s-1}{\ell-m}=(k-m)\binom{s}{k-m}\) and
\(\binom{s-1}{\ell-m}\le\binom{s}{k-m-1}\).
Averaging over uniform \(k\)-sets of lifted copies would therefore bound \(T\) by
a constant times the mean proposed potential increment, since each term uses
\(d_B(s+d_B)^{\gamma-1}\). A set repeating a base has probability \(O_k(1/n)\),
and each proposed increment is at most \(L^\gamma/\gamma\). Conditional on no
such repetition we have exactly the desired edge law. Consequently
\begin{equation}\label{eq:drift}
 T\le C_k D\Phi+C_k L^\gamma/(\gamma n),
\end{equation}
where \(D\Phi\) is the conditional expected increment per occurrence. This
additive allowance is important for nonfree group actions.

\subsubsection*{Restoring a marked occurrence}

In the graph with one less occurrence, restore a uniform root edge. If the level
stays \(r\), write \(A\) for the set of its other lifted copies outside $\mathcal
C$. This set is nonempty, since the restored
edge is not fatal. The new class is exactly $\mathcal C\cup R(A)$. For a copy
\(y\in W\), equality in all surviving minimisers means that whenever \(y\)
differs from the root all members of \(A\) agree with the root, precisely the
stated intersection of relations.

Use the weight \(h=p_u(s/L)^\gamma\). When \(s\) increases by \(d_A\), \(p_u\)
increases by at most \(C_k d_A/L\), by a union bound over the new copies with
$C_k=2\ell$ for
$n\ge2k^2$. Also \(p_u\le C_k s/L\). Concavity of the power thus gives
\[
 h_{\rm new}-h_{\rm old}\le C_k L^{-1-\gamma}d_A(s+d_A)^\gamma.
\]
Given the root, each admissible \(\ell\)-set of lifted copies has probability at
most \(C_k L^{-\ell}\). Choices within $\mathcal C$ number at most
\(\binom{s-1}{\ell-m}\) because the untransformed root is excluded. Thus the mean
increase on surviving insertions is bounded by \(C_k L^{-\gamma}T\). If the
earlier level was \(r-1\), every earlier minimiser remains a minimiser when the
insertion increases the minimum. The new \(h\) is then at most the earlier \(h\).

Write \(B_r(z)=\E[(s/L)^\gamma z^\Delta;\caps]\) at the terminal root. At a
deterministic time $t$, let an independent uniform root have
degree $J=\deg u$ and put $c_j^r(t)=\E[\ind_{\{V=r,J=j\}}h]$.
The root degree has law $\Pois(kt/n)$ independently of the remainder.
Given $J$, the incident list is independent and identically distributed.
Mark one entry and use $j\Pp(J=j)=(kt/n)\Pp(J=j-1)$. The two
possible levels before restoration give
\[
 j c_j^r(t)\le \frac{kt}{n}\left(c_{j-1}^r(t)+c_{j-1}^{r-1}(t)
 + C_k L^{-\gamma}\E[\ind_{\{\deg u=j-1\}}T]\right),
\]
with the negative level omitted. Multiply by $z^{j-1}$, sum in $j\ge1$
and integrate. Since $\int_0^{\Lambda n}\sum_j c_j^r(t)z^j\,dt=B_r(z)$, this gives
\[
 B'_r(z)\le k\Lambda(B_r+B_{r-1})+
 C_{k,\Lambda}L^{-\gamma}\int_0^{\Lambda n}\E[z^{\deg u}T]\,dt .
\]
To bound the integral, fix the root for the whole process. Let
$J_t$ be its degree at time $t$, let $\Phi_t$ be its potential and
put $t_*=\Lambda n$. At an arrival time $t$ use the weight
$z^{J_{t-}}$ just before the arrival. As the arrival rate is one,
conditioning on the past gives
\[
 \begin{aligned}
 \int_0^{t_*}\E[z^{J_t}D\Phi_t]\,dt
 &=\E\sum_{t\le t_*}z^{J_{t-}}(\Phi_t-\Phi_{t-})\\
 &\le \frac{L^\gamma}{\gamma}\E z^{J_{t_*}}
 = \frac{L^\gamma}{\gamma}e^{k\Lambda(z-1)} .
 \end{aligned}
\]
The sum is over arrivals. The inequality holds pathwise before
averaging, because all jumps are nonnegative and the degree weight
can only increase. The second term of \eqref{eq:drift} contributes
at most $\Lambda L^\gamma e^{k\Lambda(z-1)}/\gamma$ up to a constant.
Multiplication by $L^{-\gamma}$ cancels the size factor in both terms.

For the last comparison, let $Y(1)=1$ and
\[
 Y'(z)=2k\Lambda Y(z)+C_{k,\Lambda}e^{k\Lambda(z-1)}/\gamma .
\]
We have $B_{-1}=0$ and $B_r(1)\le1$. If $B_{r-1}\le Y$, then
$(B_r-Y)'\le k\Lambda(B_r-Y)$, so $B_r\le Y$ on $[1,\infty)$.
Induction and an integrating factor give
\[
 B_r(z)\le Y(z)\le e^{2k\Lambda(z-1)}
       \big(1+C_{k,\Lambda}(z-1)/\gamma\big).
\]
Now $p_u^a\le C_k(s/L)^\gamma$ and $\gamma=\ell a$, proving
\eqref{eq:gf}. The time cap makes the degree generating
functions finite at every finite $z$.

%% file: contract.tex
\section{Identification at one and two roots}\label{sec:contract}

Imagine contracting a set of vertices to a single vertex. Its list
of incident edges is now longer than that of a typical vertex.
We compare the cost of this change with the degree of an endpoint
of a crossing. A degree generating function with a \emph{fixed}
positive power in \eqref{eq:gf} would make this comparison too
expensive. Varying the power keeps the cost exponential in the
number of contracted vertices.

\subsection{A single distinguished vertex}

Set $M_{k-1}=0$ and put \(M_n=\sup_{k\le v\le n,r\ge0}\E[Z;\tau_r\le\Lambda v]\).
It is finite at every \(n\), since a positive root hazard is at least
\(1/(b^\ell\binom{v-1}{\ell})\). For any \(w\ge1\) and reference size \(v<n\),
set \(a=\min(1/\ell,1/\log(w+1))\) in \eqref{eq:gf}. H\"older gives
\begin{equation}\label{eq:holder}
 \E[w^\Delta;\caps]\le
 \E[Z^{-a}w^{(1+a)\Delta};\caps]^{1/(1+a)}
 M_{n-1}^{a/(1+a)}
 \le C e^{Cw}\sqrt{1+M_{n-1}} .
\end{equation}
Here \(w^{1+a}\le ew\), and the polynomial factors can be absorbed by increasing \(C\).

Consider an instance on $N<n$ vertices and a fixed set $U$ of
size $1\le h\le N/4$. Identifying \(U\) restricts the colours there to be equal
and retains all occurrences, even degenerate ones. We will use an extra parameter
\(t\ge1\) at a particular vertex \(y\in U\). For a process with time parameter
\(v\) define
\[
 A_{N,r}(U,y,t)=
 \int_0^{\Lambda N}\E\left[
 t^{\deg y}\ind_{\{V(G)\le r<V(G/U)\}}\right]\,dv .
\]
\begin{lemma}[One distinguished vertex]\label{lem:star}
For $N$ sufficiently large, $1\le h\le N/4$ and $t\ge1$, uniformly
in $U,y$ and $r$,
\begin{equation}\label{eq:star}
 A_{N,r}(U,y,t)\le C e^{C(h+t)}\sqrt{1+M_{n-1}}.
\end{equation}
\end{lemma}

\begin{proof}
The weight \(t^{\deg y}\) in the Poisson expectation multiplies all occurrence
intensities meeting \(y\) by \(t\), with normaliser \(\exp((t-1)kv/N)\le
e^{k\Lambda t}\). Edges meeting \(U\) in at least two vertices have expected
count at most \(C_k v(h^2+th)/N^2\) in the new law. Their integrated cost fits
\eqref{eq:star}. For all other edges, the quotient is an unchanged base plus a
star of mean \(w z\), where
\[
 w=h-1+t,\qquad z=v\binom{N-h}{k-1}/\binom Nk\le k\Lambda.
\]
The base and star are independent, with ordinary uniform marks. The reference
star of mean \(z\) gives an ordinary process on \(v_0=N-h+1\) vertices at time
\(\theta v\), where \(\theta=\binom{v_0}k/\binom Nk\) is bounded away from zero
and \(\theta N\le v_0\).

The inequality $\theta N\le v_0$ follows by taking the first factor $v_0/N$ in
the ratio of falling factorials. For the event defining $A_{N,r}$ the base must
have cost at most $r$,
since all its edges are present in the original instance. Condition on it and an
independent infinite star list. If the first failure is at length \(i\ge1\), the
Poisson tail from \(i\) is at most \(e^{wz}-1\) times the mass at \(i-1\) under
mean \(wz\). In particular,
\[
 \frac{\Pp(\Pois(wz)\ge i)}{\Pp(\Pois(z)=i-1)}
 \le (e^{wz}-1)e^{-(w-1)z}w^{i-1}\le e^z w^{i-1}
 \qquad(z>0).
\]
Let $G_j$ consist of the base and the first $j$ star edges. Put
$I=\inf\{j\ge0:V(G_j)>r\}$, with $\inf\varnothing=\infty$.
Thus $I=0$ if the base itself fails. Write $u$ for the identified
vertex. Since one edge increases the cost by at most one, independence
of the next star edge gives, for $i\ge1$,
\[
 \Pp(I=i\mid G_{i-1})=\ind_{\{V(G_{i-1})=r\}}p_u(G_{i-1}).
\]
Thus the probability of failure after identification with a feasible
base, apart from the exceptional edges already counted, is bounded by
\[
 \begin{aligned}
 \sum_{i\ge1}\Pp(I=i)\Pp(\Pois(wz)\ge i)
 &\le e^z\sum_{j\ge0} w^j\Pp(\Pois(z)=j)
       \E[\ind_{\{V(G_j)=r\}}p_u(G_j)]\\
 &\le e^{k\Lambda}\E_{\theta v}
       [w^{\deg u}\ind_{\{V=r\}}p_u].
 \end{aligned}
\]
Here $j=i-1$. Mixing $G_j$ with the Poisson weights on the first
line produces precisely the reference process, since its star has
mean $z$ and its base is independent of the star. Exchangeability
lets us take $u$ uniform. Changing time from $v$ to $\theta v$ and using
\eqref{eq:hazard} bounds the integral by
$e^{k\Lambda}\theta^{-1}\E[w^\Delta;\caps]$. Apply \eqref{eq:holder}
at size $v_0<n$ and restore the normalising factor at most
$e^{k\Lambda t}$. Since $w=h-1+t$, we obtain \eqref{eq:star}.
The dependence on $h$ and $t$ is additive in the exponent.
\end{proof}

\subsection{Two distinguished vertices in ordinary two-colouring}

This estimate is needed only for \(q=2\), \(K=\{\mathrm{id}\}\), \(k\ge3\). It
also works for ordinary colouring with more colours.
\begin{lemma}[Two distinguished vertices]\label{lem:tworoot}
On a reference process of size \(N<n\), let \(x\ne y\) be fixed. Write \(x\sim
y\) for equality in \emph{all} minimisers. For \(1\le t\le N\),
\begin{equation}\label{eq:tworoot}
 \int_0^{\Lambda N}\E\left[
 t^{\deg x+\deg y}\ind_{\{V=r,\ x\sim y\}}\right]\,dv
 \le C e^{Ct}\sqrt{1+M_{n-1}}.
\end{equation}
\end{lemma}

\begin{proof}
For bounded \(N\) this follows directly from the finite time cap.

At a fixed time expose the star of \(x\) of degree \(i\). Delete \(x\) and
identify all its neighbours \emph{together with \(y\)}. If a feasible assignment
of cost at most \(r\) remained, placing \(x\) opposite \(y\) would satisfy all
those star edges at zero further cost, impossible on the event in
\eqref{eq:tworoot}. This persists if the merged set is augmented to \(\ell i+1\)
vertices with choices independent of the remaining process. At \(i=0\) the event
is impossible. For \(\ell i+1\le(N-1)/4\) the remaining graph is a process on
\(N-1\) vertices at time \((N-k)v/N\). Apply \eqref{eq:star} to it, tilting the
remaining degree of \(y\). Conditional on \(i\), the number of star edges also
incident to \(y\) is binomial with parameters \(i,\ell/(N-1)\). The mean of its
\(t\)-weight is bounded by \((1+\ell)^i\) since \(t\le N\). The estimate
\eqref{eq:star} is uniform over the revealed list. Multiplying by the degree
weight of \(x\) and summing costs at most
\[
 C e^{Ct}\sqrt{1+M_{n-1}}\sum_{i\ge1}
 \frac{(k\Lambda)^i}{i!}t^i(1+\ell)^i e^{C\ell i}
 \le C' e^{C't}\sqrt{1+M_{n-1}} .
\]
For the omitted \(i\ge c_k N\), insert \(2^{\deg x-c_k N}\). The joint generating
function of \((2t)^{\deg x}t^{\deg y}\) is bounded by \(\exp(Ct+Ct^2/N)\), since
the common Poisson part has mean \(O(1/N)\). Thus the omitted contribution is at
most
$\Lambda N 2^{-c_kN}\exp(Ct+Ct^2/N)\le C'\exp(2Ct)$ for $t\le N$. This proves
\eqref{eq:tworoot} without any independence assumption for the two degrees.
\end{proof}

\subsection{Deleting the selected root}

\begin{proof}[Proof of Theorem~\ref{thm:terminal}]
We now close the induction. It suffices to treat $n\ge16k^2q$.

In the size \(n\) process, condition at deterministic time on degree \(j\) of an
independent uniform root \(u\). Its link consists of \(j\) independent
\(\ell\)-sets. Write \(N=n-1\), \(h=\ell j\). Conditional on the link and its
marks, the remainder is an independent size \(N\) process at time \(\rho v\),
\(\rho=(n-k)/n\), with \(\rho n\le N\). The degree factor is at most
\((k\Lambda)^j/j!\). Terms with \(h>N/4\) have bounded total occupation even
without any further event, by a Poisson tail. For smaller \(h\), a repeated
neighbour costs at most \(O_k(j^2/N)\) in probability given \(j\). Its integrated
contribution including the degree factor is summable. At \(j=0\) a positive
\(p_u\) is impossible.

Assume distinct neighbours, \(V=r\), and \(p_u>0\). A partner at another base is
related to \(u\) by a fixed permutation in every minimiser. For \(q\ge3\), change
coordinates at each neighbour by the relative permutation between it and \(u\) in
their unique common star edge. Given the star, these changes
compose the remaining marks with fixed group elements, preserving
their independent uniform laws. Identifying all these neighbours in the
transformed remainder must destroy feasibility at cost \(r\). Otherwise at least
two root colours give zero additional cost, and one breaks the fixed relation, a
contradiction. For \(q=2,K=S_2,k\ge3\) make the same changes except for one extra
flip on one neighbour in each edge. After identification each edge already has
two different literal values. Both root choices are again available. Thus
\eqref{eq:star} at \(t=1\) suffices in these cases.

\subsubsection*{Two colours with no signs}

Split the \(h\) neighbours into two nonempty sets meeting each link edge, for
example one chosen neighbour per edge versus the rest. Identify each set
separately to roots $x,y$, as in
Figure~\ref{fig:two}. This is possible because $\ell\ge2$ and we have
already excluded repeated neighbours.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[font=\small,
  xpart/.style={draw=tealblue,circle,fill=tealblue!15,line width=.75pt,minimum size=6mm,inner sep=.8pt},
  ypart/.style={draw=redbrown,rounded corners=1pt,fill=redbrown!9,line width=.75pt,minimum size=6mm,inner sep=.8pt}]
  \node[draw=ink,circle,minimum size=6.7mm,inner sep=.8pt] (u) at (-2.25,0) {$u$};
  \foreach \i/\z in {1/1.05,2/0,3/-1.05}{
   \draw[draw=ink!72,rounded corners=3.8mm] (-.43,\z-.405) rectangle (2.03,\z+.405);
   \draw[ink!75] (u)--node[midway,fill=white,inner sep=1pt] {$e_{\i}$} (-.43,\z);
   \node[xpart] at (0,\z) {$x_{\i}$};
   \node[ypart] at (1.6,\z) {$y_{\i}$};
  }
  \draw[ink,-{Stealth[length=2mm]},thick] (2.45,0)--(5.47,0)
   node[midway,above]{delete \(u\)}
   node[midway,below]{merge columns};
  \node[xpart] at (6.25,.6) {$x$};
  \node[ypart] at (6.25,-.6) {$y$};
  \node[anchor=west] at (6.65,.6) {$\gets\{x_1,x_2,x_3\}$};
  \node[anchor=west] at (6.65,-.6) {$\gets\{y_1,y_2,y_3\}$};
 \end{tikzpicture}
 \caption{Two colours and three incident edges $e_i=\{u,x_i,y_i\}$.
 In the remaining hypergraph identify the vertices in each column.
 If $x$ and $y$ have different colours, either choice at $u$ satisfies
 all three original edges.}
 \label{fig:two}
\end{figure}

If the two identifications leave no assignment of cost at most
$r$, identifying their union also fails and \eqref{eq:star} applies.
Otherwise every feasible assignment of the quotient must
give $\sigma(x)=\sigma(y)$. Indeed distinct colours already satisfy every
incident edge and give both choices for \(u\). Equal colours allow extension with
the opposite colour, so the optimum of the quotient cannot be below \(r\). It is
therefore exactly \(r\) with \(x\sim y\).

Edges of the remainder meeting the union in at least two vertices cost \(O_{k,\Lambda}(h^2)\) after
integration. In their absence the two distinguished stars have their reference
intensities multiplied respectively by the two set sizes. The reference graph has
\(N-h+2\) vertices and the same rate correction as before with this new size. It
also requires no edge through both distinguished roots. The mean number of such edges
is $O(1/N)$. Conditioning the reference process on their absence
therefore divides by a probability at least $e^{-C/N}$. We can
then drop the indicator of absence in the upper bound and use
the unconditioned reference process. The density
ratio on the other edges is at most \(h^{\deg x+\deg y}\), by the Poisson mass
functions. Apply \eqref{eq:tworoot}, valid because $h\le N/4\le N-h+2<n$ as $h=\ell j\ge2$. This
bounds the integrated probability by \(C e^{Ch}\sqrt{1+M_{n-1}}\).

By \eqref{eq:hazard}, the factor $Z$ cancels $p_u$ on
$\{p_u>0\}$. The time integral that remains is taken at a uniform
root. Retaining its \emph{deterministic-time} degree probability and
using $\rho^{-1}=O(1)$ gives
\[
 \begin{aligned}
 \E[Z;\caps]
 &=\int_0^{\Lambda n}\Pp(V=r,\ p_u>0)\,dv\\
 &\le C+C\sum_{j\ge1}\frac{(k\Lambda)^j}{j!}
       \left(j^2+e^{C\ell j}\sqrt{1+M_{n-1}}\right)
 \le C'\sqrt{1+M_{n-1}} .
 \end{aligned}
\]
The exponential factor is summable here because of $j!$. The root
degree sampled at the crossing need not be Poisson. We obtain
\[
 M_n\le\max\{M_{n-1},C\sqrt{1+M_{n-1}}\}.
\]
A fixed sufficiently large constant dominates the recurrence and initial sizes.
This proves the uniform capped first moment. Every invocation of a smaller-size
bound used the supremum over \emph{all} budgets, so no relative budget
restriction was needed.

For $r\le Rn$, take $\Lambda$ large enough that
$\Lambda\pi\ge 2R+8(\log q+1)$ with $\pi$ as in Section~\ref{sec:model}.
For each assignment the count of errors at time $\Lambda n$ is Poisson
with mean at least $\Lambda n\pi$. A lower tail and the union bound
give $\Pp(\tau_r>\Lambda n)\le e^{-n}$. The polynomial deterministic
bound on $Z$ removes the cap. \end{proof}

%% file: budget.tex
\section{From one crossing to an error budget}\label{sec:budget}

We work with independent occurrences on distinct vertices. Fix
$R\ge0$ and take $n\ge2kq$ and integer budgets $0\le r\le Rn$.
We first bound the waiting time for a second attempt to leave level
$r$. A summation identity turns that bound into a moment estimate
for the delay caused by deleting one occurrence.

\subsection{A fresh continuation}
At the crossing of level $r$ let $l$ be the number of distinct base
vertices represented in the class $\mathcal C$ of the selected endpoint.
In particular $l\ge k$, since the crossing occurrence, after normalising its root
label, supplies $k$ members of $\mathcal C$ on distinct bases. The hazard $p_u$
of an incident edge is at most
$C_k(l/n)^{k-1}$. Thus the terminal class has
$\Pp(l\le\epsilon n)\le C\epsilon^{k-1}$ by
Theorem~\ref{thm:terminal}. Write $f_m$ for the fraction of roots
with positive incident hazard at step $m$. As in
Section~\ref{sec:freeze}, the crossing identity gives
$\E\sum_{m:V(G_m)=r}f_m=\E Z\le C$. Within that stage $f_m$
is nondecreasing, so the expected number of steps with $f_m\ge\epsilon$
is at most $C/\epsilon$.

Conversely a fresh occurrence has probability at least
\[
 b^{-k}\binom lk\big/\binom nk \ \ge\ c_{k,b}(l/n)^k
\]
of being fatal. Indeed, choose one representative from $\mathcal C$ at each
base and ask for those particular marks. All such occurrences remain
fatal until the stage ends.

Discard the observed crossing edge and let $R_r$ count fresh independent
draws from the instance just before the crossing up to and including the next exit. Geometric
domination and Jensen's inequality give
\[
 \E[R_r^{(k-1)/k}\mid G_{H_r-1},u]\le C(n/l)^{k-1}\le C Z.
\]
Consequently the expectation on the left after averaging is uniformly
bounded for $r\le Rn$, by Theorem~\ref{thm:terminal}.

\begin{remark}
For ordinary graphs the square in the continuation bound has a simple
explanation. In the last feasible instance let the class sizes be
$s_i$, and put $w_i=s_i/n$, $x_i=(s_i-1)/(n-1)$. The probability of
exit on the next draw is $\kappa=\sum_iw_ix_i$. The endpoint of the
exiting pair lies in class $i$ with probability $w_ix_i/\kappa$.
Thus for $0<\beta<1$,
\[
 \kappa^{-\beta/2}\le
 \E[Z^\beta\mid G_{H_r-1}]
 =\kappa^{-1}\sum_i w_i x_i^{1-\beta}
 \le\kappa^{-\beta}.
\]
Indeed $x_i^2\le w_ix_i\le\kappa$, and the upper bound follows by
concavity. One large class and many singletons give the first scale.
Equal nontrivial class sizes give the second. Improving the residual
exponent requires information about which partitions occur.
\end{remark}

\subsection{Deleting an occurrence}

Take an independent test edge $e$ with the original mark law. The indices
$m$ at which $V(G_m)=r$ and $e$ is fatal form a final interval of the
stage, possibly empty. Write $W_r$ for its length. For any increasing
function $\Psi$ on the nonnegative integers with $\Psi(0)=0$,
\begin{equation}\label{eq:occupation}
 \E\Psi(W_r)=\E[\Psi(R_r)-\Psi(R_r-1)] .
\end{equation}
To prove this, sum the differences
$\Psi(H_r-m)-\Psi(H_r-m-1)$ over the interval. Conditional on $G_m$,
the future is independent of the test edge. Averaging the indicator
of a fatal test therefore gives the probability that the next actual
draw ends the stage. Evaluate the difference using an independent
future from $G_m$. Summing over $m$ now samples the instance immediately before
the crossing. This identity is related to the delay and lifetime
calculation of \cite[Lemma~4.3]{AL}.

Put $p=2-1/k$. Taking $\Psi(x)=x^p$ yields
$\E W_r^p\le p\E R_r^{p-1}\le C$. Fix $\Gamma>0$, let $M=\lfloor\Gamma n\rfloor$ and put
$F_r=H_r\wedge M$. Denote by $F_r^{(-i)}$ the corresponding capped
time with occurrence $i$ omitted, leaving the original time indices
unchanged. The omitted occurrence is independent of the remaining
list. Each index $m$ in the delay $[F_r,F_r^{(-i)})$ is at least $i$,
and corresponds to a different index $m-1$ in the fatal interval in
that list. Thus
\begin{equation}\label{eq:delete}
 \E(F_r^{(-i)}-F_r)^p\le C
 \qquad(1\le i\le M,\ 0\le r\le Rn).
\end{equation}

\subsection{Summation over the errors}

Suppose $F_j>F_{j-1}$. At $F_j-1$ the cost is at most $j$ by definition of $F_j$
and at least $j$ since $F_j-1\ge F_{j-1}$. This also covers $F_j=M$. Each of the $j$ bad occurrences in any one
optimum can be deleted to make all prefixes through $F_j-1$ feasible
at budget $j-1$. Hence
\[
 j(F_j-F_{j-1})^p\le
 \sum_{i=1}^M(F_{j-1}^{(-i)}-F_{j-1})^p.
\]
Taking expectations, applying Jensen and summing $j^{-1/p}$ gives
\begin{equation}\label{eq:budget}
 \frac{\E(F_r-F_0)}n\le C_{\Gamma}(r/n)^\alpha,\qquad
 C_{\Gamma}=\frac{(\Gamma C)^{1/p}}\alpha,\qquad \alpha=1-1/p ,
\end{equation}
where we have taken $R=\Gamma$. In particular, if $m_1<m_2\le M$,
$h=(m_2-m_1)/n$ and $v=\E V(G_{m_2})/n$, then
\begin{equation}\label{eq:two-times}
 \Pp(H_0\le m_1)
 \le \frac{nv}{r+1}+\frac{C_{\Gamma}}h(r/n)^\alpha
 \le 2(C_{\Gamma}/h)^{1/(1+\alpha)}v^{\alpha/(1+\alpha)}.
\end{equation}
Here $r=\lfloor n(vh/C_{\Gamma})^{1/(1+\alpha)}\rfloor$.
We may enlarge $C_{\Gamma}$ so $r\le M$, since $v,h\le\Gamma$.
The first term controls failure at budget $r$ at $m_2$, and the second
bounds the chance that the two capped times differ by at least $nh$.
There is no rounding loss, since $r+1$ strictly exceeds the unrounded
choice. When $v=0$ take $r=0$.

\subsection{The threshold and the cost above it}

Fix $0\le d<d'<D_K$. Apply \eqref{eq:two-times} in the independent
process with $m_1=\lfloor dn/k\rfloor$, $m_2=\lfloor d'n/k\rfloor$
and $\Gamma>d'/k$. Since $h\to(d'-d)/k>0$ and $v\to a_K(d')=0$,
the probability of failure by $m_1$ tends to zero.

Now take $D_K<d'<d$. At these degrees
proper colourability fails at $d'$ with probability tending to one,
whereas a budget $\lceil n(a_K(d)+\varepsilon)\rceil$ suffices at $d$
with probability tending to one. Choose $\Gamma$ larger than $d/k+1$,
uniformly on the degree interval in question. On the intersection
of the two events, for $\varepsilon$ small,
$F_r-F_0\ge\lfloor dn/k\rfloor-\lfloor d'n/k\rfloor$
with $r=\lceil n(a_K(d)+\varepsilon)\rceil$. Taking expectations in
this lower bound on the event, applying \eqref{eq:budget} and letting $\varepsilon\downarrow0$, $d'\downarrow D_K$
gives
\[
 (d-D_K)/k\le C_{\Gamma} a_K(d)^\alpha .
\]
This proves the claimed lower bound. The upper bound follows from
the Lipschitz estimate. Conditioning on distinct underlying edges gives
the simple model. Monotone coupling at degrees $d\pm\varepsilon$
and binomial tails give the graph assertions for $G(n,d/n)$.

\subsection{Width and centre}

Return to an arbitrary fixed budget bound $R$. We now choose the
time cap $\Gamma$ large in terms of $R,k,q$.
Resample the $i$th occurrence. The original and resampled streams
have the same deletion at $i$, so \eqref{eq:delete} bounds the
$p$th moment of the difference between their capped times. By
conditional Jensen the Doob differences of $F_r$ have bounded
$p$th moments. We use the von Bahr--Esseen inequality
\cite[Theorem~2]{vBE}. For clarity, the elementary estimate needed here is
\[
 |x+y|^p\le |x|^p + p\,\operatorname{sgn}(x)|x|^{p-1}y+C_p|y|^p .
\]
Here one can take $C_p=2^{2-p}$ by integrating the derivative,
since $x\mapsto\operatorname{sgn}(x)|x|^{p-1}$ has H\"older
constant $2^{2-p}$. Conditional centring and iteration give $\E|F_r-\E F_r|^p\le C M$.
By our choice of $\Gamma$, the fixed-assignment bound of
Section~\ref{sec:model} gives $\Pp(H_r>m)\le e^{-cm}$ for
$m\ge \Gamma n$. Removing the cap proves the moment claim. Markov's
inequality bounds the two tails at distance $A n^{1/p}$ by $C/A^p$.
At either endpoint the conditioning cost for a simple hypergraph
is bounded uniformly, which proves the window assertion of
Theorem~\ref{thm:groups}.

We finish with the one-sided estimate on the centre for ordinary graphs.
Set $x_n=2\E H_0/n$. The threshold and the exponential upper tail give
$x_n\to D$. Let $\rho_n(d)$ denote success in the Poisson model with
ordered independent endpoints. For $n\ge4q$, one can bound $x_n$ by
$U=2(B_0+4q+2)$, $B_0=4q(\log q+1)$. Indeed, for $m\ge B_0n$
the fixed-colouring bound gives
$\Pp(H_0>m)\le q^n e^{-m/(2q)}\le e^{-m/(4q)}$.
For $0\le d\le U$, a sufficiently large $A$ gives, with
$h_n=A n^{-1/3}$,
\[
 d\le x_n-h_n\ \Longrightarrow\ \rho_n(d)\ge e^{-d/2}(1-\eta),
 \qquad
 d\ge x_n+h_n\ \Longrightarrow\ \rho_n(d)\le\eta .
\]
Indeed the loop count is independent Poisson of mean $d/2$, and the
other count has mean $d(n-1)/2$ and standard deviation $O(\sqrt n)$.
Take $\eta=e^{-U}/8$ so that the square of the lower bound exceeds
$\eta$. For $A\ge4U$ the nonloop mean on either side is separated
from $\E H_0$ by at least $3A n^{2/3}/8$. Bound deviations of both
the count and $H_0$ at distance $A n^{2/3}/8$ by Chebyshev and the
moment estimate. The sum of these bounds is at most
$32U/A^2+C_{q,0}(8/A)^{3/2}$, so $A$ can be chosen effectively. Since
$\rho_{2n}(d)\ge\rho_n(d)^2$, we have
$x_{2n}\ge x_n-h_n-h_{2n}$ by taking $d=x_n-h_n$ whenever
this is positive. Iterating over the sizes $2^j n$ and
summing the geometric series proves $x_n\le D+C n^{-1/3}$.
This uses only the equal-size case of the merging argument in
\cite{Carenini}. It completes the proof of Theorem~\ref{thm:main}.

\begin{remark}\label{rem:effective}
For the cubic bound, no effective rate of convergence of finite-volume
costs is needed. To make the choice of constants explicit as an
algorithm, take $n\ge 16k^2q$, use $(n)_j\ge(n/2)^j$ for $j\le k$,
and overestimate all collision probabilities by the sum over pairs
of positions. Here $(n)_j=n(n-1)\cdots(n-j+1)$.
Lemma~\ref{lem:common} gives the required counting constant.
In the identification argument the time factors have reciprocal
at most $4^k$ at these sizes. All degree sums are dominated by
exponential series with polynomial factors, whose tails are bounded
by twice the next term once consecutive ratios are at most $1/2$.
For the remaining sizes use the deterministic bound on $Z$.
The recursion $M_n\le\max(M_{n-1},C\sqrt{1+M_{n-1}})$ closes with
any upper bound at least $\max(1,2C^2)$ and the initial values.
For the cap use the displayed choice of $\Lambda$ in
Section~\ref{sec:contract}. These operations give computable upper
bounds in \eqref{eq:delete} and \eqref{eq:budget}, and hence a positive
computable $c$ in \eqref{eq:cubic} for every rational upper degree bound.
\end{remark}

\subsubsection*{The finite comparison for ordinary graphs}

For a finite simple graph one can use \eqref{eq:two-times} directly
with its mean cost. Keep $M=\lfloor\Gamma n\rfloor$ and
$C_{\Gamma}$ as in \eqref{eq:budget}.
Let $S_m$ be the unordered set of the first $m$ distinct pairs in
the independent stream, $m\le N=\binom n2$. Then
\begin{equation}\label{eq:compare}
 \E V(G_m)\le \E V(S_m)=\E V(G(n,m)).
\end{equation}
Conditional on $S_m$, the multiplicities in the first $m$ draws are
exchangeable over the pairs of $S_m$, including those with multiplicity
zero. This follows by relabelling the pair types in the stream. Their
sum is $m$, so each has conditional mean one. Evaluate a fixed optimum
of $S_m$ on the first $m$ draws and take the conditional expectation.

For an integer $0\le t<m_2-m_1$, put $m'=m_1+t$, $h'=(m_2-m')/n$ and
$v_s=\E V(S_{m_2})/n$. Provided $m_2\le\min(M,N)$, we obtain
\[
 \Pp(V(S_{m_1})>0)\le
 2(C_{\Gamma}/h')^{1/(1+\alpha)}v_s^{\alpha/(1+\alpha)}
 +\min\left\{1,\left(\frac{e m'(m'-1)}{N(t+1)}\right)^{t+1}\right\}.
\]
Indeed, unless there are more than $t$ repeats, the first $m'$ draws
contain $S_{m_1}$. Use \eqref{eq:compare} at $m_2$ and
\eqref{eq:two-times} with $m_1$ replaced by $m'$. Each draw through $m'$ repeats with conditional
probability at most $(m'-1)/N$. A union bound over $t+1$ specified
positions gives the second term.

%% file: noise.tex
\section{Biased permutations and random redraws}\label{sec:noise}

Throughout this section \(k=2\), \(q\ge3\) and \(K\le S_q\) has order
\(b\ge2\). Write \(U\) for its uniform law. Fix an orientation on each edge,
using the inverse label on reversal.
A label \(g\) on \(ij\) forbids \(\sigma_i=g\sigma_j\).
After seeing the graph, a deterministic or randomised rule chooses
the orientations and prescribes every label. Independently on each
edge, retain the prescription with probability $\lambda$ and otherwise
redraw from $U$. The retention decisions and fresh labels are independent
of the prescription rule's randomness.

\begin{theorem}\label{thm:redraw}
Take $q=3$, $K=S_3$ and $G(n,\lfloor dn/2\rfloor)$. For fixed
$d<D_{S_3}$ the infimum of the probability of colourability over
all prescription rules and all $\lambda\in[0,2/5]$ tends to one.
For fixed $d>D_{S_3}$ the corresponding supremum tends to zero.
\end{theorem}

In particular, starting from identity labels and retaining with probability
\(2/5\) gives each edge probability \(1/2\) of carrying the identity.
Theorem~\ref{thm:redraw} leaves open the equality of the thresholds for identity prescriptions at
\(\lambda=0\) and \(\lambda=1\) asked for in \cite[Conjecture~2]{DMO}.

\subsection{A finite comparison by relative entropy}

On a fixed simple graph \(G\), change coordinates independently at every
vertex by uniform \(g_i\in K\). This replaces a label \(\rho_{ij}\) by
\(g_i\rho_{ij}g_j^{-1}\) and preserves the minimum number of violations.
Let \(P\) be the law of the noisy labels after this change and let
\(Q=U^{E(G)}\). With natural logarithms, put
\[
 W_\lambda(p)=\lambda p+(1-\lambda)U,\qquad
 \eta=\sup_{p\ne U}
 \frac{D(W_\lambda(p)\Vert U)}{D(p\Vert U)} .
\]
This is the contraction coefficient with uniform reference law
\cite[Theorem~4, (23) and (25)]{GP}. We apply the erasure comparison of
\cite{PW} to the total correlation of all edge labels.

\begin{lemma}\label{lem:cycle-rank}
Let \(F\) contain each edge of \(G\) independently with probability
\(\eta\), and let \(c(F)\) count components on the full vertex set,
including isolates. Then
\[
 D(P\Vert Q)\le(\log b)\,\E\big[|F|-|V(G)|+c(F)\big].
\]
The bound also holds with any upper bound on \(\eta\) in \([0,1]\).
\end{lemma}

\begin{proof}
Fix the prescriptions and put \(X_{ij}=g_i\rho_{ij}g_j^{-1}\).
On any forest the \(X_e\) are independent uniforms, by exposing the
vertex permutations outwards from a root in each component. Thus for
every edge set \(B\), a spanning forest gives
\(H(X_B)\ge (|V(G)|-c(B))\log b\).

We can equivalently pass the \(X_e\) through independent channels
\(W_\lambda\) to obtain outputs \(Y_e\). Their marginals are uniform,
so \(D(P\Vert Q)\) is their total correlation
\(\sum_e H(Y_e)-H(Y)\). Replace one channel at a time by an erasure
channel revealing its input with probability \(\eta\).
If \(R\) denotes all other current outputs, the total correlation
equals that of \(R\) plus \(I(Y_e;R)\). Conditioning on \(R\) and
averaging the defining entropy inequality gives
\[
 I(Y_e;R)
 =\E D\big(W_\lambda(\mathcal L(X_e\mid R))\Vert U\big)
 \le\eta I(X_e;R).
\]
The right side is the mutual information after replacement.
The independent mask entropies cancel, leaving
\(\sum_B\Pp(F=B)(|B|\log b-H(X_B))\). Apply the forest bound.
Randomised prescriptions follow by convexity of relative entropy.
\end{proof}

For \(m=\lfloor dn/2\rfloor\) give \(P,Q\) the same graph marginal
\(G(n,m)\). The joint divergence is the mean conditional divergence.
Cycle rank is at most the number of simple cycles, whose expectation
after thinning is at most
\[
 \sum_{\ell=3}^n\frac1{2\ell}
 \left(\frac{2m\eta}{n-1}\right)^\ell ,
\]
by counting cyclic orderings and bounding the inclusion probability
of \(\ell\) specified edges by \((m/\binom n2)^\ell\).
Thus \(D(P\Vert Q)=O(1)\) if \(d\eta<1\), uniformly in the prescriptions.
For any event \(A\) invariant under changes of coordinates, its original
noisy probability equals \(P(A)\), and binary relative entropy gives
\[
 P(A)\log(1/Q(A))\le D(P\Vert Q)+\log 2 .
\]
In particular, every such event of vanishing probability under uniform
labels still has vanishing probability after the redraws. This transfers
the limiting minimum per vertex \(a_K(d)\) throughout \(d\eta<1\).

If \(D_K\eta<1\), this also transfers the threshold at every fixed
\(d\ne D_K\). Below \(D_K\) apply the comparison directly. Above it,
take \(D_K<d'<d\) with \(d'\eta<1\) and choose a uniform subgraph
of \(\lfloor d'n/2\rfloor\) edges before the redraws. This subgraph $G'$ is uniform. Conditional on $G'$, the remaining
edges of the full graph and the rule's own randomness induce a
randomised prescription on $G'$, independent of the redraws there.
Lemma~\ref{lem:cycle-rank} therefore applies. Infeasibility passes
to the full graph.

\begin{proof}[Proof of Theorem~\ref{thm:redraw}]
First we show \(\eta\le1/5\) at \(\lambda=2/5\). Smaller retentions
follow by further redraws. Set \(\phi(x)=x\log x-x+1\) and
\[
 h(x)=\tfrac15\phi(x)-\phi(\tfrac35+\tfrac25x).
\]
We need \(\sum_{i=1}^6 h(x_i)\ge0\) for \(x_i=6p_i\) of mean one.
The second derivative is positive below \(3/2\) and negative above.
At a minimum at most one coordinate exceeds \(3/2\), by strict concavity
under a transfer between two such coordinates. Jensen's inequality
settles the case with none and permits averaging the other five otherwise.
For \(x=(1+5t,1-t,\ldots,1-t)\) the sum vanishes at zero and its
derivative for \(0<t<1\) is
\[
 \log\frac{(1+5t)(1-2t/5)^2}{(1-t)(1+2t)^2}.
\]
The numerator exceeds the denominator by \(t(30-96t+120t^2)/25>0\).
Continuity covers the endpoints.

We next verify \(D_{S_3}\le4.99\) using the available-colour weight
of \cite[Section~3]{DMO}. Order the colours independently and uniformly
at each vertex. Any feasible instance has an assignment using the first
available colour everywhere, by minimising the sum of ranks. Given the
graph, a fixed assignment succeeds with probability \((2/3)^m\).
Conditional on success, the colours blocked at the two ends of an edge
are independent uniforms among the respective two alternatives. Each
of the four pairs determines exactly one permutation. These choices
are independent across edges. At degree \(j\) the expected reciprocal
of the number of available colours is \(f_0=1/3\) for \(j=0\) and
\(f_j=1-2^{-j}\) otherwise, since all \(j\) blocks coincide with
probability \(2^{1-j}\). Thus the conditional probability of colourability
is at most \(3^n(2/3)^m\prod_v f_{\deg v}\).

For each fixed \(j\) the empirical degree frequency converges in
probability to \(e^{-d}d^j/j!\), by the one- and two-vertex
hypergeometric laws and the second moment method. Dropping factors
above degree five, the logarithm of the resulting bound divided by \(n\)
converges at \(d=4.99\) to
\[
 \log3+\tfrac d2\log(2/3)
 +e^{-d}\sum_{j=0}^5\frac{d^j}{j!}\log f_j<-0.004 .
\]
For instance, expand \(\log x\) in \(z=(x-1)/(x+1)\) through
\(2z^{39}/39\), with error at most \(2|z|^{41}/(41(1-z^2))\),
and bound \(e^d\) by its degree-40 Taylor sum with remainder at most
\(d^{41}/(41!(1-d/42))\). The program \texttt{anc/certificate.py} described
in Appendix~\ref{sec:numeric} implements these bounds in rational
arithmetic and gives an upper bound of $-0.00415208163971$.
Hence colourability has probability tending to zero. Theorem~\ref{thm:groups} and
\(4.99/5<1\) finish the proof.
\end{proof}

\subsection{Independent biased labels}

\begin{proposition}\label{prop:biased}
The graph conclusions of Theorem~\ref{thm:groups} hold for independent
labels of any law \(\mu\) with \(\mu(g^{-1})=\mu(g)>0\) on \(K\)
and positive semidefinite left convolution on \(\mathbb R^K\).
For two such laws, if their convolution operators satisfy
\(T_\mu\ge T_\nu\) as quadratic forms on \(\mathbb R^{S_q}\), then
\(a_\mu(d)\ge a_\nu(d)\) and \(D_\mu\le D_\nu\).
\end{proposition}

\begin{proof}
Write \(p\) for the empirical law of the vertex words over all minimisers.
For independent endpoints allowing loops the fatal probability is
\(\langle p,P_\mu p\rangle\), where \(P_\mu=\sum_g\mu(g)g\) acts
on words. This operator is positive semidefinite. Each orbit \(K/H\)
embeds at the level of functions into the regular representation by
lifting functions to cosets and dividing by \(\sqrt{|H|}\).
The same reasoning for \(S_q\) transfers the order assumption, extending
subgroup laws by zero. Thus the block interpolation and the label
comparison of Theorem~\ref{thm:groups} apply by convexity and order,
respectively.

Here are the changes to the terminal argument of
Section~\ref{sec:terminal}. Put \(m_*=\min_g\mu(g)\),
\(M_*=\max_g\mu(g)\), \(A=M_*/m_*\). Reversal preserves the law.
Keep the lifted class of size \(s\) and the potential unchanged, but use
\[
 p_u=\frac1{n-1}\sum_{(v,g)\in\mathcal C,\ v\ne u}\mu(g),\qquad Z=1/p_u .
\]
Nonnegative potential increments have mean at least \(bm_*\) times
their uniform-law mean, so the drift bound for \(T\) loses only a
constant factor. We have \(p_u\le 2bM_*s/L\), and a gain of \(h\)
copies increases \(p_u\) by at most \(2bM_*h/L\). Each restored
incident mark has probability at most \(bM_*\) times its uniform
probability. These bounds preserve the marked deletion estimate for
\(p_u(s/L)^a\) up to constants, including monotonicity when restoring
from the preceding level. Hence \eqref{eq:gf} holds.

When the deleted root has distinct neighbours, change coordinates there
by its incident labels before identifying them. This makes the forbidden
root colours coincide after identification. Only edges incident to the
identified set change law. Those meeting it twice are already charged
in \eqref{eq:star}. For the remaining star, conditional on origins, each
changed label has likelihood ratio at most \(A\) against \(\mu\).
First failure at list length \(i\) depends on just the first \(i\) marks,
so its probability costs at most \(A^i\) times the reference probability.
In the Poisson comparison this replaces \(w^{i-1}\) by
\(A(Aw)^{i-1}\), where \(w\) is the star intensity multiplier.
The resulting exponential cost in \(Aw\) is still summable against the
degree factorial. Repeated neighbours have the original collision bound.

Finally, if \(l\) distinct external bases are linked to the root, then
\(p_u\le l/(n-1)\). Each ordered pair among the \(l+1\) bases admits
a fatal label of mass at least \(m_*\), giving continued hazard at least
\(m_*l(l+1)/(n(n-1))\ge m_*/(2Z^2)\). The identity label alone gives
each fixed assignment violation probability at least \(m_*/(2q)\) for
\(n\ge2q\). Thus the cap removal and Section~\ref{sec:budget} apply.
\end{proof}

\begin{corollary}\label{cor:retention}
For \(\mu_\lambda=\lambda\delta_{\mathrm{id}}+(1-\lambda)U\) write
\(D(\lambda)=D_{\mu_\lambda}\). The function \(r\mapsto D(1/r)\)
is nondecreasing and concave on \([1,\infty)\).
\end{corollary}

\begin{proof}
The trivial subgroup covers \(\lambda=1\). With \(P_U\) the orthogonal
group average, \(P_{\mu_\lambda}=P_U+\lambda(I-P_U)\), giving
monotonicity. Take blocks of proportions \(w_i\), degrees \(d_i>0\)
and retentions \(\lambda_i>0\). Set
\[
 d^{-1}=\sum_i w_i/d_i,\qquad
 (d\lambda)^{-1}=\sum_i w_i/(d_i\lambda_i).
\]
For block word laws \(p_i\), \(p=\sum_iw_ip_i\), weighted
Cauchy--Schwarz on the two orthogonal components gives
\[
 d\|P_Up\|^2+d\lambda\|(I-P_U)p\|^2
 \le\sum_iw_id_i\langle p_i,P_{\mu_{\lambda_i}}p_i\rangle .
\]
Block interpolation bounds the global limiting energy by the weighted
block energies. Real proportions follow by approximation, since changing
retention by \(\epsilon\) costs at most \(d|\epsilon|/2\) per vertex
by coupling. Given convex weights \(t_i\), take \(d_i<D(\lambda_i)\)
and \(w_i=t_i d_i/\sum_jt_jd_j\). The global energy vanishes at
\(d=\sum_i t_i d_i\) and \(1/\lambda=\sum_i t_i/\lambda_i\).
Let \(d_i\uparrow D(\lambda_i)\).
\end{proof}

In particular, for \(K=S_3\) the chord between retentions \(2/5\)
and \(1\) gives \(D(1/2)\ge(2D(0)+D(1))/3\) by
Theorem~\ref{thm:redraw}. This last comparison concerns independent
labels with the identity prescription.

%% file: ending.tex
\section{Concluding remarks}\label{sec:ending}

Is the width of the colourability transition of order $\sqrt n$?
Does the cost $a(D+\delta)$ grow linearly in $\delta$ as
$\delta\downarrow0$? The two questions have a common intermediate
step in the proof.

\subsection*{How long do two vertices agree?}
Take $q\ge3$ and independent loopless pairs. If $W_r$ counts the
prefixes of cost $r$ at which an independent pair is fatal, then
\eqref{eq:occupation} gives
\[
 \E W_r^2=2\E R_r-1.
\]
We have bounded $\E R_r^{1/2}$. Can one prove, first at $r=0$ and
then for each fixed $R<\infty$, that
\[
 \sup_{n\ge4q}\ \max_{0\le r\le Rn}\E R_r<\infty\,?
\]
At zero budget the argument of Section~\ref{sec:freeze} would then
give the matching $O(\sqrt n)$ window. A uniform bound would also
allow $p=2$ in \eqref{eq:delete} and \eqref{eq:budget}, giving
$a(D+\delta)\ge c\delta^2$. Linear growth would still be open.
The isolated clique in Appendix~\ref{sec:limits} rules out uniform
moments above two for $q=3$ but leaves this question open.

There is a way to test the zero-budget case using only the
partitions before failure. Let $B_{uv}$ be the first index at which
$u,v$ freeze together, or $H_0$ if they never do. Then
\[
 \E W_0^2=\binom n2^{-1}\E\sum_{u<v}(H_0-B_{uv})^2.
\]
Sample the partition $2^j$ steps before failure, $j\ge0$, and
weight its fraction of frozen pairs by $4^j$, using zero for
negative indices. A pair of age $h>0$ contributes a weight
$\sum_{2^j\le h}4^j$ comparable to $h^2$. This counts only pairs
in the same class, whereas \eqref{eq:freeze-second} also counts
activity in different classes.

\subsection*{Is the geometric law visible in a single graph?}
Fix $d>D$ and condition $G(n,\lfloor dn/2\rfloor)$ on colourability.
Write $U(G)$ for the fraction of missing edges whose addition preserves
colourability. Theorem~\ref{thm:rates} gives
$\E U(G)\to \exp(-2\partial_d J(d,0))$. Does $U(G)$ concentrate?
The geometric survival probabilities alone leave room for fluctuations.
For a uniform missing edge $e$ and the event $A$ that it is successful,
\[
 \E[\ind_A(U(G)-U(G+e))]=\Var U(G)+o(1),
\]
where the integrand is zero on failure. Indeed the first term before
subtraction is $\E U(G)^2$ and the second is the two-step survival
probability. Thus a variance bounded away from zero would exhibit a
macroscopic change in frozen pairs even in this rare fixed-density
ensemble.

\subsection*{When do permutations change the cost?}
For graphs, let $G_\lambda$ have a Poisson number of ordered edges of
mean $dn/2$, independent endpoints and label law
$\lambda\delta_{\mathrm{id}}+(1-\lambda)\operatorname{Unif}(S_q)$.
With $\nu$ the random empirical word law, interpolation gives
\[
 a(d)-a_{S_q}(d)=\frac d2\lim_{n\to\infty}
 \int_0^1 \E\big\|(I-P_{S_q})\nu(G_\lambda)\big\|_2^2\,d\lambda .
\]
This follows by subtracting the two add-one probabilities in
\eqref{eq:word}. Does this integral tend to zero at every $d$?
It would suffice for Conjecture~2 of \cite{DMO} to prove this
for $d<D_{S_q}$. At $\lambda=1$, a global permutation of colours
permutes the set of minimisers and hence the word coordinates.
This does not imply invariance of the empirical law under a
permutation of letters with the coordinates held fixed.
For $q=3$ and $d<5$, the entropy argument in Section~\ref{sec:noise}
already removes the interval $[0,2/5]$. Indeed concentration of
$V/n$ under the uniform law transfers to the prescription of all
identities. The coupling of Section~\ref{sec:model} changes only
$O(1)$ occurrences in expectation to remove loops and repeats and
$O(\sqrt n)$ to fix the count. Thus the limiting mean costs at the
two ends of this interval agree, and the integrand is nonnegative.

%% file: rates.tex
\section{Rare colourable graphs and the next edge}\label{sec:rates}

Throughout this section we use ordinary graph colouring with \(q\ge3\)
and write \(D=d_q\). In the simple graph process expose the edges of
the complete graph in a uniformly random order. Put
\[
 p_{n,m}(s)=\Pp(V\le\lfloor ns\rfloor\text{ after }m\text{ edges}),
 \qquad s\ge0.
\]
We also consider the process \(G_m\) of independent loopless pairs,
with the same notation for its probabilities. All consecutive counts
use the same budget. For \(s=0\) the limiting exponential rate in the
independent ordered-pair model is due to Bayati, Gamarnik and
Tetali~\cite{BGT}. Rivoire~\cite[Section~IV]{Riv} studied rare
colourable graphs by the cavity method.

An exponential rate alone gives little control over the effect of
one more edge. We first vary the Poisson mean to centre the edge
count at the desired value. We then compare consecutive counts by
marking an isolated vertex or a leaf. An edge incident to a leaf
can always be satisfied, the observation behind Wilson's use of
bystanders~\cite[Section~2]{Wilson}.

\begin{theorem}\label{thm:rates}
For either process and any sequence \(2m/n\to d>0\), the limits
\[
 -n^{-1}\log p_{n,m}(s)\longrightarrow J(d,s),\qquad
 \frac{p_{n,m+1}(s)}{p_{n,m}(s)}
 \longrightarrow \exp(-2\partial_d J(d,s))
\]
are common to both models. For fixed \(s\), \(J(\cdot,s)\) is locally
\(C^{1,1}\) on the positive axis. Both \(J\) and its degree derivative
are positive precisely when \(s<a(d)\).
If $s<a(d)$, conditional on meeting the budget at $m$, the number of further
edges up to and including the first failure converges to the geometric
law on the positive integers with parameter $1-\exp(-2\partial_d J(d,s))$,
with convergence of all positive moments.

For some \(b,c,C>0\), all sufficiently small \(\delta>0\) and
\(0\le s\le b\delta^3\),
\[
 c\delta^4\le J(D+\delta,s)\le C\delta^2.
\]
In finite size, if \(2m/n=D+\delta\), then
\(p_{n,m}(s)\le C\exp(-cn\delta^4)\) in the same range.
\end{theorem}

The geometric law concerns a deterministic observation time conditioned
on survival. Conditioning on the last feasible graph would bias the
law by the probability that the next edge causes failure.

\subsection{Interpolation at different densities}

Start with \(M\sim\Pois(un/2)\) independent ordered pairs, including
loops. Write \(V(n,u)\) for the optimum. Split the vertices into blocks
of sizes \(n_i\) and proportions \(w_i=n_i/n\). For
\(u^{-1}=\sum_i w_i/u_i\) we have the stochastic domination
\begin{equation}\label{eq:rateblocks}
 V(n,u)\ \le_{\rm st}\ \sum_i V(n_i,u_i)
\end{equation}
with independent terms on the right. Indeed, take global and local
Poisson means \((1-t)un/2\) and \(tu_i n_i/2\). For any bounded
increasing \(f\), Poisson differentiation gives
\[
 \frac{d}{dt}\E f(V)=\frac n2\E\left[
 (f(V+1)-f(V))\sum_C
 \left\{\sum_i w_i u_i x_{iC}^2-u\left(\sum_i w_i x_{iC}\right)^2\right\}
 \right]\ge0 .
\]
Here \(x_{iC}\) is the fraction of block \(i\) in a class \(C\) of
vertices equal in every optimum. An insertion raises \(V\) precisely
when both endpoints belong to the same class. The inequality is
Cauchy--Schwarz.

At equal densities, \eqref{eq:rateblocks} and Fekete's lemma give
\(\E V(n,u)\ge na(u)\) and existence of
\[
 I(u,s)=\lim_n -n^{-1}\log\Pp(V(n,u)\le\lfloor ns\rfloor).
\]
Indeed block budgets add to at most the full budget. The empty graph
bounds the rate by \(u/2\). Adding an independent Poisson process and
requiring no new edges gives \(0\le I(v,s)-I(u,s)\le(v-u)/2\) for
\(v\ge u\). Taking rational block proportions in \eqref{eq:rateblocks}
gives joint convexity in $(1/u,s)$ in the interior, by local
boundedness. Indeed use block budgets $\lfloor n_i s_i\rfloor$ and
global budget $\lfloor\sum_i n_i s_i\rfloor$. Continuity at \(s=0\) follows by thinning with deletion
probability \(\eta\in(0,1)\). On success all bad edges of one optimum
are deleted with probability at least \(\eta^{ns}\), whence
\[
 0\le I(u,0)-I(u,s)\le u\eta/2+s\log(1/\eta).
\]
Thus \(I(u,s)=0\) exactly for \(s\ge a(u)\), by concentration away from
the mean and continuity at equality. Exponential concentration at fixed
positive deviations follows by coupling to \(\lfloor un/2\rfloor\)
pairs and using the Poisson tail and bounded differences.

We shall use two other product laws, independent Poisson counts of
mean \(u/n\) on unordered nonloop pairs, and independent indicators
of odds \(u/n\) on those pairs. Both have the same rate \(I\).
Removing the independent loops changes the probability by at most
the reciprocal of the probability of no loops, $e^{u/2}$. Conditioning
the nonloop counts to be at most one gives the indicator law and
increases success probability by a factor at most $\exp(O(1))$.
For the other direction, discarding repeats can only improve success.
The resulting indicators have parameter $1-e^{-u/n}\ge u/(n+u)$,
so reducing this parameter to $u/(n+u)$ can only improve it further.

\subsection{Regularity and the count tilt}

Fix \(s\) and put \(A=\{V\le\lfloor ns\rfloor\}\). In the last two
product laws, conditioning on \(M=m\) gives the two processes of the
theorem. For \(t=\log u\), let
\[
 F_n(t)=n^{-1}\log\sum_{m\ge0}p_{n,m}(s)b_{n,m}e^{tm},
 \quad
 b_{n,m}=\frac{((n-1)/2)^m}{m!}
 \quad\text{or}\quad
 \binom{\binom n2}{m}n^{-m},
\]
respectively. For indicators the sum stops at $\binom n2$.
Then \(F_n\) is convex and converges to
\(F(t)=e^t/2-I(e^t,s)\). Convexity of \(I\) in \(1/u\) orders its
one-sided degree derivatives from left to right, while convexity of
\(F\) gives the reverse order. Thus \(I'= \partial_u I\) exists and
for \(0<u<v\) these two convexities give
\[
 (u/v)^2 I'(u,s)\le I'(v,s)
 \le (u/v)I'(u,s)+(1-u/v)/2.
\]
In particular $I'$ is locally Lipschitz. These derivatives also have a
direct meaning. For an instance $G$ write $\kappa(G)=\sum_C(|C|/n)^2$
over the classes of equality in all optima. For both the ordered
Poisson model and the binomial graph with parameter $u/n$,
\begin{equation}\label{eq:conditional-moment}
 2I'(u,s)=\lim_n \E[\ind_{\{V=\lfloor ns\rfloor\}}\kappa(G)\mid A].
\end{equation}
Indeed the derivatives of the convex functions $F_n$ converge to $F'$
even at moving parameters, by bounding slopes between those of two
fixed chords. The same argument applies with loops, replacing $n-1$
in the Poisson coefficient by $n$. In that model Poisson
differentiation of success gives exactly the conditional expectation
on the right for twice the derivative of the finite negative log
probability per vertex. For binomial edges use odds $e^{t_n}/n$ with
$t_n=\log(u/(1-u/n))$. Differentiation of minus the log probability
per vertex in $t$ gives $u/n^2$ times the conditional expected number
of absent pairs whose insertion breaks the budget. This follows by
conditioning on all other pairs in each summand. The expected number
of present pairs under $A$ is $O(n)$ by monotonicity. Ignoring them
and allowing the diagonal thus costs $o(1)$ after normalisation.

For example, at $s=0$ the limiting conditional moment vanishes at
and below $D$. Above $D$ it lies in $(0,1-D/u]$, by convexity in
reciprocal degree and the derivative bounds above. In contrast, for
the unconditioned ordered Poisson graph $\mathcal G_n(t)$ of mean degree $t$,
\[
 a'_+(D)=\lim_{\epsilon\downarrow0}\lim_{n\to\infty}
 \frac1{2\epsilon}\int_D^{D+\epsilon}\E\kappa(\mathcal G_n(t))\,dt.
\]
This follows by integrating the add-one formula. The right derivative
exists by convexity of $a$ in reciprocal degree from
\eqref{eq:rateblocks}. The conditional identity at $D$ leaves the
sign of this unconditioned slope open.

We next show that \(F\) is strongly convex on compact intervals.
Under either product law let \(X,Y\) count isolated vertices and
vertices of degree one. Write \(h=u(n-1)/n\), \(\Xi=hX-Y\), and
use a subscript \(A\) for conditioning. Attaching a leaf at an isolated
vertex preserves \(V\). Conversely, deleting the edge at a marked leaf
gives a marked isolate. The ratio of the two graph weights is \(u/n\),
so
\begin{equation}\label{eq:rateleaf}
 \E_A[Yf(G)]=\frac un\E_A
 \sum_{v\ {\rm isolated}}\sum_{w\ne v} f(G+vw).
\end{equation}
Testing \(1,M,\Xi\) gives \(\E_A \Xi=0\),
\(\operatorname{Cov}_A(\Xi,M)=-h\E_A X\) and
\(\Var_A \Xi\le 2(1+h)h\E_A X\), since a single insertion changes
\(\Xi\) by at most \(2(1+h)\). The event \(A\) is decreasing,
so positive association of product measures gives
\(\E_A X\ge\E X\ge ne^{-u}\). Hence
\[
 F_n''(t)=n^{-1}\Var_A M\ge \frac{h e^{-u}}{2(1+h)}
\]
by Cauchy--Schwarz. This lower bound passes to strong convexity of
the limit on compact intervals.

For fixed $u$ we record two exponential estimates under \(A\). Taking \(f=e^{v\Xi}\)
in \eqref{eq:rateleaf} gives
\[
 \left|\frac{d}{dv}\log\E_A e^{v\Xi}\right|
 \le nh(e^{2(1+h)|v|}-1).
\]
Thus \(\Pp_A(|\Xi|>\epsilon n)\le 2e^{-c_\epsilon n}\) for fixed
\(\epsilon>0\). Also \(\Pp_A(X<2\rho n)\le e^{-cn}\) for some
\(\rho>0\). Indeed positive association reduces this to the
unconditional law. In the Poisson model restrict to \(M\le Cn\)
with exponentially small error. Given \(M\), the mean of \(X\)
is \(n(1-2/n)^M\) and changing one pair affects at most four
vertices. Bounded differences suffice, and conditioning on no repeats
gives the indicator case.

\subsection{Exact and consecutive counts}

A fixed balanced colouring gives
\((1-1/q)e^t/2\le F(t)\le e^t/2\).
Consequently \(F'\) increases continuously from zero to infinity.
There is a unique \(\lambda>0\) with
\begin{equation}\label{eq:ratedual}
 2F'(\log\lambda)=d=\lambda(1-2I'(\lambda,s)).
\end{equation}
We claim that for every sequence \(2m/n\to d>0\),
\begin{equation}\label{eq:ratefixed}
 \lim_n -n^{-1}\log p_{n,m}(s)
 =J(d,s)=\sup_{t\in\mathbb R}\{td/2-F(t)\}
                  +\tfrac d2(1-\log d).
\end{equation}
Indeed, retaining just the \(m\)-term of \(F_n\) and using Stirling's
formula gives the lower bound. For the reverse bound choose \(t_\eta\)
with \(F'(t_\eta)=d/2+\eta\). Under the normalised summands defining
\(F_n(t_\eta)\), \(M/n\) lies within \(\eta/2\) of \(d/2+\eta\)
with probability tending to one. This follows by exponential Markov
bounds of both signs since the limiting scaled log moment generating
function is \(F(t_\eta+v)-F(t_\eta)\).
In this interval every success probability is at most \(p_{n,m}(s)\)
for large \(n\). Replace them by this upper bound and use
\[
 n^{-1}\log(b_{n,j} e^{t_\eta j})
 = (j/n)(1-\log(2j/n)+t_\eta)+o(1)
\]
uniformly there. Letting \(\eta\downarrow0\) gives the matching
bound since \(t_\eta\to\log\lambda\).

By strong convexity the inverse of \(F'\) is locally Lipschitz.
Differentiating \eqref{eq:ratefixed} at its unique maximiser gives
\(2\partial_d J=\log(\lambda/d)\), proving the asserted regularity.
If \(s\ge a(d)\) then \(I(d,s)=I'(d,s)=0\), so \(\lambda=d\)
and \(J=0\). Otherwise \(I(d,s)>0\) and convexity in reciprocal
degree gives \(I'(d,s)>0\), since the rate vanishes at smaller
degrees. Thus \(\lambda>d\) and \(J\ge I(d,s)>0\).

Take \(u=\lambda\) in the product laws. By \eqref{eq:ratefixed}
and Stirling's formula, \(\Pp_A(M=j)=\exp(-o(n))\) for both
\(j=m,m+1\), since the maximiser is precisely \(\log\lambda\).
The exponential estimates for \(X,\Xi\) therefore persist at these
counts. In \eqref{eq:rateleaf} use
\[
 f(G)=\frac{\ind_{\{M=m+1\}}}{\max(X,\rho n)}.
\]
The left side is \((\lambda+o(1))\Pp_A(M=m+1)\), since
\(Y/\max(X,\rho n)\) is bounded and converges to \(\lambda\)
at that count. The right side is \((\lambda+o(1))\Pp_A(M=m)\),
as \(X\) changes by at most two. The conditional adjacent-count ratio
therefore tends to one. Its unconditional counterpart tends to
\(\lambda/d\). Bayes' formula proves the probability ratio in
Theorem~\ref{thm:rates}. Survival for \(j\) more steps has conditional
probability \(p_{n,m+j}(s)/p_{n,m}(s)\), proving the geometric law.

\subsubsection*{Two ways of sampling a rare graph}

Suppose $s<a(d)$. Write $p_j=p_{n,j}(s)$, $\xi=d/\lambda<1$ and
let $W$ be the waiting time in Theorem~\ref{thm:rates}. For any
$1\le j=o(n)$ the consecutive ratios give
$\log\Pp(W>j)=j(\log\xi+o(1))$. Moreover the ratios stay uniformly
below one while $2(m+j)/n$ ranges from $2m/n$ to any fixed higher
degree. Otherwise a convergent subsequence contradicts the ratio
limit, since $a$ is nondecreasing. For $M=m+j\ge Cn$ with $C$
sufficiently large and $r=\lfloor ns\rfloor$,
\[
 \Pp(W>j)\le p_m^{-1}q^n\binom Mr(1-\rho)^{M-r}\le e^{-cM}.
\]
Each colouring violates at least a fraction $\rho>0$ of all pairs.
Choose $r$ exceptional positions, then require success at the others.
The bound holds also without replacement, and $p_m^{-1}=\exp(O(n))$.
In the simple model count exhaustion as failure. This proves uniform
exponential tails and the asserted moment convergence.

Now condition instead on $H_r=m+1$ and restart from the preceding
graph with a fresh continuation. In the simple case reshuffle all
pairs absent at $m$, including the discarded failing edge. For fixed $j\ge0$,
\[
 \Pp(R_r>j\mid H_r=m+1)
 \le\frac{p_{m+j}-p_{m+j+1}}{p_m-p_{m+1}}
 \longrightarrow \xi^j .
\]
The conditioning weights each surviving graph by its next-step
failure probability. On every successful path this probability
can only grow. It is zero below the budget boundary, and at the
boundary the family of optima can only shrink. For simple graphs
all previously fatal missing edges remain missing. Replacing the
initial weight by the final one gives the inequality. The constants
need not be uniform as the density approaches $D$.

\subsection{The near-critical bounds}

Local Lipschitz continuity of \(\partial_d J(d,0)\) and its vanishing
at \(D\) give \(J(D+\delta,s)\le J(D+\delta,0)\le C\delta^2\).
For the lower bound we prove a finite-size inequality that uses the
whole cost curve. In the ordered Poisson model put $r=\lfloor ns\rfloor$
and $A=\{V(n,u)\le r\}$. If $M$ counts the edges, differentiation gives
\[
 -u\frac{d}{du}\log\Pp(A)=\E M-\E[M\mid A].
\]
Couple the counts of all ordered pairs under the conditional law
below their original independent counts. Indeed, expose one pair at
a time. Given the preceding conditioned counts, the next mass function
is reweighted by the decreasing probability of success over the
remaining coordinates. The same uniform quantile orders the two
counts. To reach $A$ we must delete at least $(V(n,u)-r)_+$ edges.
The mean difference is therefore at least $n(a(u)-s)_+$ by
\eqref{eq:rateblocks}. Integration gives
\begin{equation}\label{eq:finite-rate}
 -\frac1n\log\Pp(V(n,d)\le r)
 \ge\int_0^d(a(u)-s)_+\,\frac{du}{u}.
\end{equation}
In the limit the left side is $I(d,s)\le J(d,s)$, by testing
$t=\log d$ in \eqref{eq:ratefixed}. In particular linear growth of
$a$ at $D$ would imply quadratic growth of $J(\cdot,0)$.

Take $d=D+\delta$ with $0<\delta\le1$ and let $c_0$ be the constant
in \eqref{eq:cubic} for $B=D+1$. If $s\le c_0\delta^3/16$, the part
of the integral over $[D+\delta/2,D+\delta]$ is at least
$c_0\delta^4/(32d)\ge c\delta^4$, where $c=c_0/[32(D+1)]$.
When $m=dn/2$ is an integer, the probability of at most $m$ Poisson draws is bounded below by a constant. Given any
such count, the probability of avoiding loops and repeats is also
bounded below uniformly for large $n$, by multiplying the successive
avoidance probabilities. Requiring only the absence of loops gives
the independent loopless model. In either case, success is at least
as likely at the smaller count as at $m$. Thus \eqref{eq:finite-rate}
gives the asserted finite-size bound, after increasing the prefactor
to cover the remaining sizes.

\subsection{Finite differences at fixed edge count}

Here is a separate finite-size consequence of the leaf calculation.
Consider any event $A$ on simple graphs unchanged by adding an edge
from an isolated vertex to any other vertex. Write $p_m=\Pp_m(A)$ for its probability in
$G(n,m)$ and $z_m=\sqrt{-\log p_m}$, allowing infinity. On each compact
positive interval of $2m/n$ there are $a,C>0$ independent of $A$ with
\begin{equation}\label{eq:leafroot}
 |\min(z_{m+1},a\sqrt n)-\min(z_m,a\sqrt n)|\le C/\sqrt n.
\end{equation}
In particular if $p_{m_0}\ge\eta>0$, then for $|m-m_0|\le c n$
in that interval, with $c$ sufficiently small and $n$ large,
\[
 p_m\ge\exp\left[-\left(\sqrt{\log(1/\eta)}
                + C|m-m_0|/\sqrt n\right)^2\right].
\]

Indeed $X,Y$ still count isolates and leaves. Mark an isolate and
one possible neighbour, then add the connecting edge. The inverse
operation deletes the edge at a marked leaf. Normalising the counts
by the total numbers of marks gives
\[
 \frac{\E_m[X\ind_A]}{\E_m X}=
 \frac{\E_{m+1}[Y\ind_A]}{\E_{m+1}Y}.
\]
For $L=X$ or $Y$ the hypergeometric law gives $\E_m L\ge c_0n$.
In the exposure martingale for $L$, completions after two different
next edges can be matched by transposing those edges, changing $L$
by at most four. Hoeffding's inequality gives
$\log\E_m e^{t(L-\E_m L)}\le2mt^2$. Conditional Jensen and optimisation
over $t$ of either sign yield
\[
 \left|\frac{\E_m[L\mid A]}{\E_m L}-1\right|
 \le C_0 z_m/\sqrt n\qquad(p_m>0).
\]
If both $z$'s exceed $a\sqrt n$ there is nothing to prove. Otherwise
take $2C_0a<1/2$. The larger probability has normalised conditional
mean at least $1/2$. The marking identity and $L\le n$ force the smaller
probability to be at least $c_0/2$ times the larger. Thus both $z$'s
are at most $2a\sqrt n$ for large $n$. Taking logarithms gives
$|z_m^2-z_{m+1}^2|\le 2C_0(z_m+z_{m+1})/\sqrt n$, as required.
Increasing $C$ covers the remaining finite sizes by the truncation
in \eqref{eq:leafroot}.

For the original budget event let $S_j$ count successful simple
graphs with $j$ edges. At $2m/n\to d>0$ the tilted estimates above
give $X,Y\ge c n$ with exponentially high conditional probability.
Deleting a marked leaf increases $X$ by at most two, and attaching a
leaf increases $Y$ by at most two. Weighting each operation by the
reciprocal of an upper bound on its number of marked preimages gives
\[
 \frac{S_{m-1}}{S_m}\ge \E_{m,A}\frac{Y}{(n-1)(X+2)},
 \qquad
 \frac{S_{m+1}}{S_m}\ge \E_{m,A}\frac{(n-1)X}{Y+2}.
\]
By Cauchy--Schwarz $S_{m-1}S_{m+1}/S_m^2\ge1-O(1/n)$.

\subsection{Trees and the 2-core under rare conditioning}

Take a uniform simple graph with \(2m/n\to d>1\), conditioned
on proper \(q\)-colourability. Coja-Oghlan, Krivelevich and
Vilenchik~\cite{CKV} studied agreement up to relabelling in this
ensemble at high density. Here we count vertices and edges left
after repeatedly stripping leaves and isolated vertices. Write \(J(d)=J(d,0)\) and set
\[
 \lambda=d e^{2J'(d)},\qquad x=e^{-d+J(d)-dJ'(d)},\qquad z=\lambda x.
\]
\begin{proposition}\label{prop:ratecore}
We have \(0<z<1/e\). Let \(T\in(0,1)\) solve \(T=ze^T\).
The isolated vertex fraction converges in probability to \(x\).
For the maximal subgraph \(\mathcal C_2\) of minimum degree at least two,
possibly empty, the limits in probability are
\[
 \frac{|V(\mathcal C_2)|}{n}\longrightarrow (1-T)(1-T/\lambda),
 \qquad
 \frac{|E(\mathcal C_2)|}{n}\longrightarrow d/2-T+T^2/(2\lambda).
\]
\end{proposition}

For $1<d<D$ we have $\lambda=d$ and $x=e^{-d}$, giving the usual
unconditioned $2$-core sizes.

\begin{proof}
By \cite{AM}, \(D>2\), so \(z=de^{-d}<1/e\) through \(d=2\).
For \(d\ge2\), \eqref{eq:ratefixed} gives \(J''(d)\ge-1/(2d)\)
almost everywhere. Hence
\((\log z)'=1/d-1+(2-d)J''\le-1/2\)
almost everywhere, and local Lipschitz continuity permits integration.

Let \(S(n,m)\) count labelled colourable graphs. We need
\begin{equation}\label{eq:ratecounts}
 n\frac{S(n,m-1)}{S(n,m)}\longrightarrow\lambda,\qquad
 \frac{S(n-1,m)}{S(n,m)}\longrightarrow x.
\end{equation}
The first follows from the adjacent probability ratio and the
binomial coefficients. For the second, marking isolates gives
\(\E[(X)_i]=(n)_i S(n-i,m)/S(n,m)\) for \(i=1,2\), with falling
factorials. We proved \(\E X\ge cn\) above at the exact count,
uniformly on compact degree intervals by subsequence extraction.
Using $\E X^2\ge(\E X)^2$ gives
\[
 \frac{S(n,m)S(n-2,m)}{S(n-1,m)^2}
 \ge\frac{n}{n-1}\left(1-\frac{1}{\E X}\right),
\]
and hence
\[
 \log S(n,m)-2\log S(n-1,m)+\log S(n-2,m)\ge-C/n.
\]
For \(j/n\to u\) near one, Stirling's formula yields
\[
 \frac{\log S(j,m)-m\log n}{n}
 \longrightarrow g(u)=\tfrac d2(1+\log(u^2/d))-uJ(d/u).
\]
Adding \(C'j^2/n\) to \(\log S(j,m)\) makes it convex in \(j\)
near \(n\). Bound its adjacent slope at \(n\) by the secants to
\(\lfloor(1\pm\epsilon)n\rfloor\), let \(n\to\infty\) and then
\(\epsilon\downarrow0\). Subtracting the quadratic slope leaves
\(g'(1)=-\log x\), proving \eqref{eq:ratecounts}. The marked
moments now give \(X/n\to x\) in probability.

Let \(C_k\) count tree components of size \(k\) and \(P_k\) count
oriented bridges whose head side after deletion is a tree of size
\(k\). By Cayley's formula and free extension over trees,
\begin{align*}
 \E C_k&=\binom nk k^{k-2}\frac{S(n-k,m-k+1)}{S(n,m)},\\
 \E P_k&=\binom nk k^{k-1}(n-k)\frac{S(n-k,m-k)}{S(n,m)}.
\end{align*}
For fixed \(k\), \eqref{eq:ratecounts} gives respective limits
after division by \(n\) of \(c_k=k^{k-2}z^k/(k!\lambda)\) and
\(t_k=k^{k-1}z^k/k!\). The same limits hold in probability.
Marking two distinct components uses disjoint sets. For two disjoint
head trees with both tails outside their union, the count in the
second factorial moment is
\[
 \binom nk\binom{n-k}k k^{2k-2}(n-2k)^2
 \frac{S(n-2k,m-2k)}{S(n,m)}.
\]
These pair counts divided by \(n^2\) tend to \(c_k^2,t_k^2\),
respectively. All remaining bridge pairs lie in components of size
at most \(2k\), giving \(O_k(n)\) pairs. Indeed bridge sides within
a component are nested, disjoint or cover it. Equal size precludes
proper nesting and disjoint sides with a tail in the other side
must be opposite orientations of one bridge.

The ratios in \eqref{eq:ratecounts} converge uniformly on compact
degree intervals to the indicated continuous functions of \(2m/n\),
since they hold along every convergent sequence. Thus for small
\(\epsilon>0\) and \(0\le i\le\epsilon n\),
\[
 \frac{S(n-i-1,m-i-1)}{S(n-i,m-i)}\le\frac{\zeta}{n-i}
 \quad\text{for some }\zeta<1/e.
\]
Multiplying cancels the falling factorial in the two counts above
(use one extra vertex deletion for components), giving
\(\E(kC_k+P_k)\le Cne^{-ck}\) up to \(\epsilon n\).
With high probability there are no such objects of sizes between
\(\lceil\log^2 n\rceil\) and \(\epsilon n\). Moreover, for
\(j=\lceil\log n\rceil\), deleting \(j\) incident edges gives
\[
 \Pp(\deg v\ge j)\le\binom{n-1}j S(n,m-j)/S(n,m)\le(C/j)^j.
\]
Hence the maximum degree is at most \(j\) with high probability.
In any larger tree component or bridge side, root at an arbitrary
vertex or at the head, respectively. A deepest vertex with subtree
size at least \(\lceil\log^2 n\rceil\) has subtree size at most
\(1+j\lceil\log^2 n\rceil\), giving a forbidden intermediate bridge
side. This and the exponential bound justify summation in probability.

Splitting a labelled rooted tree at its root gives
\(\sum_k t_k=T\), on the smaller branch of \(T=ze^T\).
Integration of \(T/z\) gives
\(\sum_k c_k=(T-T^2/2)/\lambda\), and \(\sum_k kc_k=T/\lambda\).
In components with nonempty core, each edge outside the core cuts off
a tree in exactly one direction and accounts for one outside vertex.
A tree component contributes \(2(k-1)\) oriented bridges. Thus the
limiting fractions per vertex outside the core are
\(\sum_k(t_k-(k-2)c_k)\) for vertices and
\(\sum_k(t_k-(k-1)c_k)\) for edges. Subtraction gives the result.
\end{proof}

\subsection{Other constraints with the same probability ratio}

We record the scope of the ratio argument, which does not use the
terminal bound. Assume $km/n\to d>0$.
Allow independent draws of uniform $k$-sets or a uniform simple
$k$-uniform hypergraph. Marks are independent and $k\ge2$.

\begin{proposition}\label{prop:ratio-extension}
Consider the group model of Section~\ref{sec:model}, uniform random
$k$-SAT with independent literal signs, or parity equations with
even $k$ and fair independent right-hand sides. For each fixed
$s\ge0$ the two sampling conventions have a common rate $J(d,s)$,
locally $C^{1,1}$ in $d>0$. With $a(d)$ denoting the corresponding
limiting mean number of violations per vertex,
\[
 \frac{p_{n,m+1}(s)}{p_{n,m}(s)}\longrightarrow e^{-k\partial_d J(d,s)}.
\]
Both $J$ and $\partial_d J$ are positive exactly when $s<a(d)$.
In this range, conditional on meeting the budget at $m$, the waiting
time through the first failure converges with all positive moments
to the geometric law with parameter $1-e^{-k\partial_d J(d,s)}$. For simple marked instances count exhaustion as
failure, so the waiting time is at most $\binom nk+1-m$.
\end{proposition}

\begin{proof}
We give the modifications to the argument above. For ordered positions
sampled independently the probability of a fatal constraint is a
nonnegative combination of $k$th powers of absolute values of linear
functions of the empirical word law. For the group model this is
\eqref{eq:word}, including signed not-all-equal clauses. For $k$-SAT
it is $2^{-k}x^k$, with $x$ the fraction of constant words. Each
literal must be false in every optimum. For parity, view the word
at $v$ as a class $z_v$ in $H=\mathbb F_2^\Omega/\langle\mathbf1\rangle$.
A sum of words must be constant, after which one of the two right-hand
sides fails. Character orthogonality gives the probability
\[
 \frac1{2|H|}\sum_{\chi\in\widehat H}
       \left(n^{-1}\sum_v\chi(z_v)\right)^k.
\]
Evenness makes each summand a power of an absolute value.
The interpolation for colouring and satisfiability goes back to
\cite[Proposition~2]{BGT}. For block averages $x_i$, H\"older
gives $u|\sum_i w_ix_i|^k\le\sum_iw_i u_i|x_i|^k$ when
$u^{-1/(k-1)}=\sum_iw_iu_i^{-1/(k-1)}$. Thus \eqref{eq:rateblocks}
holds with these degrees and $I$ is convex in $u^{-1/(k-1)}$.

The expected number of Poisson draws with repeated positions is
bounded. These form a separate process, so requiring every draw to have
distinct positions costs a bounded probability factor. Use mean
$u n/k$ spread over the $\binom nk$ possible sets, changing $u$ by
a factor tending to one if needed. The comparison with independent
indicators still holds by retaining the first mark on repeated sets.
Now $F(t)=e^t/k-I(e^t,s)$, with the same two convexities yielding
local Lipschitz bounds for $I'$. A fixed balanced assignment satisfies
a positive fraction of constraints. This gives $F(t)\ge c e^t$.

In \eqref{eq:rateleaf} an isolate has $\binom{n-1}{k-1}$ choices
of incident set, each with Poisson mean or indicator odds
$un/(k\binom nk)$. Average over its fresh mark as well. Each
constraint extends over that isolate, so the identity holds with
$h=u$ and $\Xi$ changes by at most $k(1+h)$. For positive association
first condition on preassigned lists of marks. Isolation is independent
of these marks. This proves the same variance and exponential bounds.
The coefficient of $e^{tm}$ in the count sum, apart from $p_{n,m}$,
is $(n/k)^m/m!$ or $\binom{\binom nk}m(n/(k\binom nk))^m$.
Hence the argument for \eqref{eq:ratefixed} replaces every $d/2$
by $d/k$. For $s<a(d)$ we have $I(d,s)>0$. Since
$I(u,s)\le u/k\to0$ as $u\downarrow0$, reciprocal-power convexity
gives $I'(d,s)>0$. This needs no threshold theorem for these models. The leaf
calculation for two consecutive counts gives the
stated ratio. Finally every fixed assignment violates a positive
fraction of marked sets. For sampling without replacement, the
probability of satisfying $j$ specified positions is the normalised
elementary symmetric mean of the per-set success probabilities.
It is at most the $j$th power of their arithmetic mean by Maclaurin's
inequality. This supplies the same exponential tail for large counts.
\end{proof}

The stopped-graph comparison needs separate care with marks. A set
admitting a fatal mark can be used up by a successful mark in the
simple process.

%% file: variational.tex
\section{A variational test for linear onset}\label{sec:variational}

For ordinary graph colouring with \(q\ge3\), Kang and McDiarmid
\cite{KM} ask whether \(a(D+\delta)=\Theta(\delta)\) as
\(\delta\downarrow0\). Here \(D=d_q\). We give two equivalent tests
using Panchenko's formula~\cite{Potts}. The interpolation upper
bound for the graph Potts model goes back to Contucci, Dommers,
Giardin\`a and Starr~\cite[Theorem~4.2]{CDGS}. The passage to
zero temperature has a counterpart for satisfiability in
\cite[Theorem~2.2 and Section~4]{SAT}. Here we vary the intensity
of the auxiliary Poisson process independently of the mean degree
of the graph.

A trial \(T\) consists of a depth \(r\ge1\), marks
\(0<y_0<\cdots<y_{r-1}<\infty\) and a measurable map
\[
 w\colon[0,1]^r\longrightarrow
 \{t e_c\mid 0\le t\le1,\ 1\le c\le q\}.
\]
Use independent uniform coordinates at each input site. Write
\(\mathcal T\) for the composition of the conditional transforms
\(X\mapsto-y_i^{-1}\log\E_i e^{-y_iX}\), deepest level first,
averaging the coordinates at level \(i\) of all sites jointly given
the earlier levels. For independent input warnings \(w_j=t_j e_{c_j}\)
put
\[
 \begin{aligned}
 A_m&=\min_{1\le c\le q}\sum_{j=1}^m w_{j,c},
 & B&=\ind_{\{c_1=c_2\}}\min(t_1,t_2),\\
 P_T(\lambda)&=\E_{m\sim\Pois(\lambda)}\mathcal T A_m,
 & B_T&=\mathcal T B .
 \end{aligned}
\]
In particular the count is outside the conditional transforms.

\begin{proposition}\label{prop:var}
For \(d>0\),
\begin{equation}\label{eq:var}
 a(d)=\sup_T\{P_T(d)-dB_T/2\}
     =\sup_{T,\lambda>0}\{P_T(\lambda)-\lambda^2 B_T/(2d)\}.
\end{equation}
\end{proposition}

\begin{proof}
At inverse temperature \(\beta>0\), let the pressure be the limiting
expected log partition function per vertex, with weight
\(\exp(-\beta H)\) for a colouring with \(H\) errors. The graph
case of \cite[Theorem~2.4 and (2.11)--(2.14)]{Potts} gives this
pressure as an infimum. The trial inputs are probability vectors
$m_j$ on the colours. In the convention of \cite[Definition~2.1
and (2.4)--(2.5)]{Potts}, the marks satisfy
$0<\zeta_0<\cdots<\zeta_{r-1}<1$ and the independent site
coordinates are indexed by the nonroot levels only.
The vertex and edge factors for \(l\) incoming sites and for two
sites respectively are
\[
 \sum_c\prod_{j=1}^l(1-bm_{j,c}),\qquad
 1-b\langle m_1,m_2\rangle,\qquad b=1-e^{-\beta}.
\]
The functional applies the cascade logarithmic averages to the log
factors, averages the first over \(l\sim\Pois(d)\), and subtracts
\(d/2\) times the second.

Each trial remains an upper bound on pressure if the vertex count
mean is replaced by \(\lambda\) and the edge coefficient by
\(\lambda^2/(2d)\). Indeed, in \cite[Appendix~A, (A.1)--(A.4)]{Potts}
take graph edge intensity \(udn/2\), one-site intensity
\((1-u)\lambda\) per vertex and correction intensity
\(un\lambda^2/(2d)\). The endpoints give the stated factors.
For each replica word, the square in the pressure derivative,
after extracting the original negative prefactor, becomes
\[
 R^2-2(\lambda/d)RM+(\lambda/d)^2M^2\ge0,
\]
where \(R,M\) are the empirical and trial word frequencies of (A.4).
Only the three Poisson coefficients change. The logarithmic expansion
is absolutely convergent at every finite \(\beta\).

Divide by \(-\beta\), reversing the bound. The cascade identity
\cite[(A.1)]{Potts} now gives \(\mathcal T\) on the local costs with
\(y_i=\beta\zeta_i\). For a probability vector with largest and
second largest entries \(x,z\), choose a top colour \(c\) and set
\(t=\min(1,\beta^{-1}\log(x/z))\), taking \(t=1\) if \(z=0\).
For a single incoming factor \(W=1-bm_a\) put \(U=t\ind_{\{a=c\}}\).
For the edge factor \(W\) put \(U=B\). In both cases
\[
 q^{-2}e^{-\beta U}\le W\le 2q e^{-\beta U}.
\]
Indeed the factors average the penalty over one or two independent
colour draws. Disagreeing top choices give the lower bound directly.
For agreeing tops, choose a second colour at the smaller gap, or use
the penalised top choices if the gap is capped. For the upper bound
use \(1-x\le(q-1)z/x\) and a union bound on deviations from the tops.
Summing the vertex weights over colours adds at most
\(\log(q)/\beta\) to the error in the minimum. Each conditional
transform is monotone and translation invariant, hence nonexpansive
in the uniform norm. Thus for fixed \(d,\lambda\) the trial error is
\(O_{q,d,\lambda}(1/\beta)\), uniformly in the hierarchy.

The pressure divided by \(-\beta\) differs from \(a(d)\) by at most
\(\log(q)/\beta\), by comparison with the best term. Every warning
is realised by the probability vector proportional to
\((e^{\beta w_c})_c\), and every fixed trial is available for
\(\beta>y_{r-1}\). Taking the limit gives the upper bound \(a(d)\)
on every term of the second supremum. Conversely, at \(\lambda=d\)
the uniform approximation applied to near-minimisers of the pressure
gives the reverse bound for the first supremum.
\end{proof}

\subsection{The slope at the transition}

For \(P_T(\lambda)>0\) define
\[
 D(T,\lambda)=\frac{\lambda^2 B_T}{2P_T(\lambda)},\qquad
 H(t)=\sup_{D(T,\lambda)\le D+t} P_T(\lambda).
\]
By \eqref{eq:var}, \(D=\inf_{T,\lambda}D(T,\lambda)\) over these
trials. For \(0<t<D\), evaluation at degree \(4D\) gives
\(H(t)\le2a(4D)\). Writing each trial value at \(D+t\) as
\(P_T(\lambda)(1-D(T,\lambda)/(D+t))\) gives, for \(0<\theta<1\),
\[
 \frac{(1-\theta)t}{D+t}H(\theta t)\le a(D+t)
 \le\frac{t}{D+t}H(t).
\]
Divide by \(t\), let \(t\downarrow0\), then \(\theta\downarrow0\).
As \(H\) is nondecreasing,
\begin{equation}\label{eq:varslope}
 a'_+(D)=\frac1D\lim_{t\downarrow0}H(t)
 =\frac12\lim_{\eta\downarrow0}
   \sup\{B_T\mid P_T(D)-DB_T/2\ge-\eta\}.
\end{equation}
To check the second equality, keep \(\lambda=D\) fixed in the
second supremum of \eqref{eq:var}. Every trial in the displayed
set gives
\(a(D+t)\ge-\eta+DtB_T/(2(D+t))\).
Send \(\eta\downarrow0\) before \(t\downarrow0\). Conversely choose
a trial within \(t^2\) of the first supremum at \(D+t\). Evaluating
the second supremum at degree \(D\) with \(\lambda=D+t\) gives
\[
 a(D+t)\le t^2+\frac{(D+t)t}{2D}B_T .
\]
This trial has vanishing gap at intensity \(D\), since \(P_T\) is
uniformly 1-Lipschitz by Poisson coupling and
\(0\le A_{m+1}-A_m\le1\).

Thus linear onset is equivalent to the existence of a sequence of
near-maximising trials at \(D\) with edge term bounded away from zero.
Theorem~\ref{thm:main} gives \(H(t)\ge c t^2\) for small \(t\).
It leaves the positivity of the limit in \eqref{eq:varslope} open.

\subsection{Effective approximation}

For rational \(d>0\) the ordered Poisson means
\(\E V(n,d)/n\) of Section~\ref{sec:rates} have infimum \(a(d)\)
by subadditivity. They are computable by enumerating the pairs and
colourings at each count and truncating with the Poisson first-moment
tail. They therefore approximate \(a(d)\) from above by taking
successive minima of certified upper bounds with error at most $1/n$
at size $n$. From below enumerate the
first supremum in \eqref{eq:var} with rational marks and dyadic step
maps of rational amplitude. These values are computable by finite
sums and the same tail bound. For density, average $w$ on the
dyadic cubes of side $2^{-j}$. The averages converge almost everywhere
by martingale convergence. On each cube replace the average by a
nearest point of the finite set $\{h2^{-j}e_c:0\le h\le2^j,\ h\in
\mathbb Z,\ c\in[q]\}$. The error at a point relative to $w$ is at
most twice the error of the average plus $2^{-j}$. The edge cost
$B=\sum_c\min(w_{1,c},w_{2,c})$ is continuous even at zero amplitude.
For each fixed count, bounded convergence through the conditional
integrals gives convergence of the functional, also for converging
positive marks. The vertex cost is bounded by the count, so averaging
over the count preserves convergence. The two searches compute
\(a(d)\), and the Lipschitz bound extends this to computable degrees.

Finally choose an effective integer \(B>D\), for instance \(32q^2\)
by a Poisson lower tail for one colouring and a union bound.
By Remark~\ref{rem:effective}, take an effective rational \(c>0\) in the cubic bound of
Theorem~\ref{thm:main} on \([D,B]\). Each rational \(d\in(0,B)\)
gives \(D\ge d-(a(d)/c)^{1/3}\), while a certificate \(a(d)>0\)
gives \(D<d\). Dovetailing the computations gives arbitrarily close
lower and upper bounds by taking rational degrees tending to \(D\)
from either side. This proves computability of \(D\) without a test for exact
vanishing of $a(d)$.

For rational $d>D$ find a rational $0<\epsilon<a(d)$. On
$[d-\epsilon,d]$ the Lipschitz bound gives $a(u)\ge\epsilon/2$.
The integral bound of Appendix~\ref{sec:rates} gives
$J(d,0)\ge I(d,0)\ge\epsilon^2/(2d)$. The binomial rate is also
$I(d,0)$ by the odds comparison at $u=d/(1-d/n)$ and monotonicity.
Thus one can take $c_d=\epsilon^2/(4d)$ for all sufficiently large
$n$, without a claim on how large $n$ must be.

%% file: numeric.tex
\section{A three-atom bound for three colours}\label{sec:numeric}

Ayre, Coja-Oghlan and Greenhill~\cite{ACG} give a variational upper
bound on the colouring threshold and illustrate it with a single atom
at \(1/4\), obtaining \(4.697\). Following their suggestion to optimise
over distributions of finite support, we use three atoms and bound
the rounding and truncation errors. For comparison, the numerical
prediction of Zdeborov\'a and Krzakala~\cite[Table~II]{ZK} is
\(4.687(2)\), with the uncertainty in the last digit indicated
in parentheses. Write \(a_3(d)\) for the limiting
minimum number of monochromatic edges per vertex at mean degree \(d\).

\begin{proposition}\label{prop:three-atoms}
For ordinary graph colouring,
\[
 d_3<4.6865077,\qquad a_3(4.686508)>1.5\cdot 10^{-9}.
\]
\end{proposition}

\begin{proof}
Use atoms and weights given by the following exact rationals.
\[
 \begin{aligned}
 10^6(\alpha_1,\alpha_2,\alpha_3)&=(74237,371787,944898),\\
 10^6(w_1,w_2,w_3)&=(546431,342918,110651).
 \end{aligned}
\]
In \cite[(1.9)--(1.10)]{ACG} the trial can be any probability
measure on $[0,1]$. Our atoms lie in this interval, the weights are
positive and they sum to one. Split the Poisson count in (1.9) by
atom type.
The counts \(N_i\) are independent with laws \(\Pois(dw_i)\). Put
\[
 S(N)=\sum_{j=1}^3(-1)^{j+1}\binom3j
       \prod_{i=1}^3\left(1-\frac{j(1-\alpha_i)}3\right)^{N_i},
 \qquad x_{i\ell}=\frac{(1-\alpha_i)(1-\alpha_\ell)}3 .
\]
The functional for this trial is
\[
 F_d=\E\log S(N)-\frac d2\sum_{i,\ell=1}^3 w_iw_\ell\log(1-x_{i\ell}).
\]
To see the sign of the truncation error, let each message of type \(i\)
forbid no colour with probability \(\alpha_i\), and otherwise forbid
one uniformly chosen colour, independently. Inclusion--exclusion gives
\(S(N)\) as the conditional probability that some colour remains
available. With \(N_*=\sum_iN_i\), even a specified colour survives with
probability at least \((2/3)^{N_*}\). Hence
\((2/3)^{N_*}\le S(N)\le1\). Omitting all terms with \(N_*>30\) gives an
upper bound on \(F_d\). The rational calculation below yields
\begin{equation}\label{eq:trial-bounds}
 \begin{aligned}
 F_{4.6865077}&\le -0.00000000720469,\\
 F_{4.686508}&\le -0.00000003731934 .
 \end{aligned}
\end{equation}
The truncated expression is continuous in \(d\), so the first sign
persists at some strictly smaller degree. For $q\ge3$,
\cite[Theorem~1.3]{ACG} gives noncolourability with probability
tending to one in $G(n,d/n)$ above the infimum of degrees for which
the infimum of the trial functional is negative. Thus the result of Ayre, Coja-Oghlan and Greenhill alone
places the colourability threshold strictly below $4.6865077$.
Theorem~\ref{thm:main} identifies this threshold with $d_3$.

\smallskip
\noindent\emph{The energy estimate.}
For the second claim take the trial in (2.16)--(2.18) of~\cite{ACG}.
A message \(\rho\) of type \(i\) is the uniform distribution on three
colours with probability \(\alpha_i\), and otherwise a point mass at a
uniform colour. Let \(\E_*\) average the independent messages conditional
on the types and counts. With \(t=e^{-\beta}\), define
\[
 X=\sum_{c=1}^3\prod_{h=1}^{N_*}(1-(1-t)\rho_h(c)),\qquad
 Y=1-(1-t)\sum_{c=1}^3\rho'(c)\rho''(c),
\]
where the two edge types are drawn independently with weights \(w_i\).
This is an admissible law of laws of colour distributions, an element
of $\mathcal P^3([3])$ in the notation of \cite{ACG}. Here
$\mathcal P$ denotes the space of probability measures. With
$Z_\beta$ the partition function for penalty $\beta$ per violation,
Corollary~2.11 and (2.12) of~\cite{ACG} give, for $0<y<1$ and $\beta>0$,
\[
 -\beta y\, a_3(d)\le
 \limsup_n\frac yn\E\log Z_\beta(G(n,d/n))
 \le \phi_{\beta,y}
 =\E\log\E_*X^y-\frac d2\E\log\E_*Y^y .
\]
For the first inequality retain one optimum in the partition
function. The binomial edge count differs from $\lfloor dn/2\rfloor$
by $O(\sqrt n)$ in mean absolute deviation. Coupling by the same
edge order and using the unit increment bound gives
$\E V(G(n,d/n))/n\to a_3(d)$.
If every colour occurs as a point mass, then \(X\le3t\). Otherwise
\(X\le3\). Consequently
\[
 \log\E_*X^y\le y\log3+\log S(N)+e^{-\beta y}/S(N).
\]
Here \(\E[1/S(N)]\le\E(3/2)^{N_*}=e^{d/2}\). For edge types \(i,\ell\)
the only exception to \(Y\ge2/3\) can occur when both messages are
point masses on the same colour, an event of probability \(x_{i\ell}\).
Hence \(\E_*Y^y\ge(2/3)^y(1-x_{i\ell})\), and the negative coefficient
of the edge term gives
\[
 \phi_{\beta,y}\le F_d+
 y\left(\log3+\frac d2\log(3/2)\right)+e^{-\beta y+d/2}.
\]
Take \(y=10^{-10}\), \(\beta y=24\). For \(d<5\) the bracket is less
than \(3\), and the exponential is less than \(5\cdot10^{-10}\)
since \(\sum_{j=0}^{28}(43/2)^j/j!>2\cdot10^9\).
At \(d=4.686508\) this gives
\(\phi_{\beta,y}<-3.6\cdot10^{-8}\) by~\eqref{eq:trial-bounds}.
Dividing by \(-24\) proves the assertion.

\smallskip
\noindent\emph{Reproducing the rational calculation.}
Run \texttt{python anc/certificate.py} from the source directory with
Python~3.8 or later. The program uses only integers and fractions.
For each of the \(\binom{33}{3}=5456\) retained triples choose
\(h\ge0\) with \(u=2^h S\in(1/2,1]\). Bound
\(-\log S=h\log2+\log(1/u)\) from below using
\[
 \log\frac{1+z}{1-z}\ge
 2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1}
\]
at \(z=1/3\) and \(z=(1-u)/(1+u)\), respectively, rounding each
summand down to a multiple of \(10^{-20}\). Weight these lower bounds
by \(\prod_i(dw_i)^{N_i}/N_i!\) and multiply their sum by the positive
degree-\(51\) Taylor lower bound for \(e^{-d}\) about zero. Subtract
the result from the positive edge contribution, bounding the latter
from above with
\[
 -\log(1-x)\le\sum_{j=1}^{24}\frac{x^j}j+
                   \frac{x^{25}}{25(1-x)} .
\]
The two upper bounds in~\eqref{eq:trial-bounds} are rounded towards
positive infinity to fourteen decimal places.
\end{proof}

%% file: limits.tex
\section{Limitations of the drift and the residual estimate}\label{sec:limits}

We give two obstructions for ordinary graph colouring. The first concerns
a pointwise estimate, the second the actual law of the last colourable
graph in the independent loopless pair process.

\subsection{The drift at powers above one}

Take \(q=3\), \(k=2\), \(b=1\) and budget zero. In the notation of
Section~\ref{sec:terminal}, extend the expression
\(T=n^{-2}\sum_{x\in W}d_x(s+d_x)^a\) to \(a>1\). There is no
constant \(C_a\) such that \(T\le C_a D\Phi\) on all sparse colourable
graphs, where \(D\Phi\) is the mean increment of \(s^a/a\) on adding
a uniform pair. Here one may restrict to graphs surviving every single
insertion.

Take vertices \(u,h\) and, for \(1\le i\le m\), four more vertices
\(x_i,a_i,b_i,c_i\) with edges
\[
 ua_i,\quad ub_i,\quad a_ib_i,\quad a_ih,\quad b_ix_i,\quad
 c_iu,\quad c_ih,\quad c_ix_i .
\]
Root at \(u\) and give it colour zero. If \(h\) has colour zero, then
\(a_i,b_i\) take colours one and two in either order. We may take
\(x_i=0\) and either nonzero colour at \(c_i\), or \(x_i=a_i\) and
\(c_i=b_i\), writing vertices for their colours. The choices are
independent across gadgets. If \(h=1\), the unique local state in the
displayed vertex order is \((0,2,1,2)\). Interchange one and two for
\(h=2\).

Thus \(s=1\) and the only related pairs in \(\calR\) are \(h,x_i\).
Adding \(uh\) gives \(s=m+1\). Every other pair can be separated with
\(h=0\) by the choices above. In those colourings only \(h\) and the
vertices \(x_i\) of the at most two touched gadgets can be forced to
agree with \(u\), so \(s\le4\). Consequently, with \(n=4m+2\),
\[
 T=\frac{m(m+1)^a+m\,2^a}{n^2}\asymp_a m^{a-1},
 \qquad D\Phi=O_a(1+m^{a-2}).
\]
The ratio diverges. This rules out the direct drift comparison without
an additive error. A bound averaged over random graphs might still hold.

\subsection{An isolated clique under the terminal law}

Fix \(q\ge2\), put \(v=q+1\), \(e=\binom v2\), \(\beta=e-v\) and
\(m=\lfloor n/4\rfloor\). Let \(E_n\) be the event that the first
\(m\) draws contain an isolated \(K_v\), each internal pair appearing
exactly once, and the remaining pairs have forest support. We claim
\[
 n^\beta\Pp(E_n)\longrightarrow
 c_q=\frac{2^{-e-1/2}}{v!}\exp(-v/2+5/16),\qquad
 \Pp(R_0>\lfloor n/20\rfloor\mid E_n)\ge\tfrac12
 \quad(n\ge10v^2).
\]
Here \(R_0\) counts fresh independent draws from the last proper graph
through the first failure of that continuation.

Write \(N=n-v\), \(B_j=\binom j2\) and let \(f(N,t)\) denote the
forest probability for the support of \(t\) independent pairs on \(N\)
vertices. For \(m\ge e\), \(N\ge2\),
\[
 \Pp(E_n)=\binom nv\frac{\fall m e}{B_n^e}
 \left(\frac{B_N}{B_n}\right)^{m-e}f(N,m-e).
\]
Indeed, assign distinct positions to the \(e\) internal pairs. The
possible seed sets give disjoint events since a second isolated clique
would make a cycle outside the first.

If \(2t/N\to d\in(0,1)\), any fixed \(h\) distinct pairs occur with
probability \(\fall t h B_N^{-h}(1+O_h(N^{-1}))\), by requiring
exactly one of each for the lower bound and counting injections for
the upper bound. Thus the joint factorial moments of simple cycle counts
of finitely many lengths \(j\ge3\) converge to those of independent
Poisson variables of means \(d^j/(2j)\). Vertex-disjoint cycles give
the product, while overlapping distinct cycles have more edges than
vertices in their union. The expected number of cycles longer than
\(J\) is at most \(\sum_{j>J}(2t/(N-1))^j/(2j)\), uniformly small
for large \(J,N\). Therefore
\[
 f(N,t)\longrightarrow
 \exp\left(-\sum_{j\ge3}\frac{d^j}{2j}\right)
 =\sqrt{1-d}\exp(d/2+d^2/4).
\]
The support ignores repeated pairs. Taking \(d=1/2\)
and using \((B_N/B_n)^{m-e}\to\exp(-v/2)\) gives the claimed constant.

On \(E_n\) the last internal pair causes the first failure. Immediately
before it, the missing endpoints in the clique form a forced class of
size two, so \(Z=n-1\). For a lower bound on survival, include the
entire outside forest through time \(m\) and add \(\ell=\lfloor n/20\rfloor\)
fresh draws. Pad each fresh draw that is not wholly outside by an
independent outside pair. Conditional on the clique and its positions,
before imposing the initial forest condition the padded outside list
consists of \(t=m-e+\ell\) independent pairs. For \(n\ge10v^2\),
\(2t/(N-1)\le3/4\), so the expected cycle count is at most
\(\sum_{j\ge3}(3/4)^j/(2j)=\log2-33/64<1/5\).
Conditioning on the initial forest therefore costs at most a factor
\(5/4\).

Before this conditioning the mean size of the component of a uniform
outside vertex is at most \(\sum_{j\ge0}(3/4)^j=4\), by counting
simple paths. Given which fresh draws cross the cut, their outside
endpoints are independent uniforms independent of the padded list.
The probability of two attachments to the same component is thus at
most \(\binom\ell2(2v/n)^2\,4/N\) before conditioning. A union bound
gives total conditional failure probability at most
\[
 \frac{\ell e}{B_n}+
 \frac54\left(\frac15+\binom\ell2\left(\frac{2v}{n}\right)^2
 \frac4N\right)<\frac12 .
\]
Indeed, excluding these events leaves a forest with at most one attachment
per tree and no new internal pair. Any proper colouring of the deficient
clique extends over these trees.

It follows that for \(\theta>0\),
\[
 \liminf_{n\to\infty}n^{\beta-\theta}\E R_0^\theta
 \ge\frac{c_q}{2\cdot20^\theta}.
\]
Uniform moments fail for \(\theta>\beta\), in particular for
\(\theta>2\) at \(q=3\). This argument leaves equality undecided.
For any \(\Lambda>0\), additionally requiring all internal draws among
the first \(\lfloor m\min(1,2\Lambda)\rfloor\) costs an asymptotic
factor \(\min(1,2\Lambda)^e\). Independent rate-one arrival times put
this prefix before \(\Lambda n\) with probability tending to one.
Thus at \(q=2\), where \(\beta=0\), every positive moment of \(Z\)
diverges even with this time cap.

%% file: references.tex
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}